\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[width=5.48in,height=8.25in,headheight=14pt,headsep=17pt]{geometry}
\usepackage{booktabs,xcolor,fancyhdr}
\definecolor{ink}{RGB}{20,64,83}
\definecolor{link}{RGB}{19,87,114}
\usepackage[colorlinks,allcolors=link,bookmarksnumbered=true,pdfencoding=auto]{hyperref}
\hypersetup{pdftitle={Terminal singularities of stable maps to smooth cubics in fourteen variables},pdfauthor={},pdfsubject={Algebraic geometry},pdfkeywords={stable maps, cubic hypersurfaces, jet schemes, terminal singularities}}
\allowdisplaybreaks[2]
\newtheorem{theorem}{Theorem}[section]
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{cor}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}

\newcommand{\F}{\mathbb F}
\newcommand{\PP}{\mathbb P}
\newcommand{\OO}{\mathcal O}
\newcommand{\MM}{\overline{\mathcal M}}
\newcommand{\wt}{\operatorname{wt}}
\newcommand{\Gr}{\operatorname{gr}}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\mld}{\operatorname{mld}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\codim}{\operatorname{codim}}
\newcommand{\rk}{\operatorname{rk}}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv\kern.1em #1}}
\numberwithin{equation}{section}
\begin{document}
\thispagestyle{plain}
\begin{center}
{\color{ink}\Large\bfseries Terminal singularities of stable maps\\[4pt]
to smooth cubics in fourteen variables\par}
\end{center}
\begin{abstract}
For every smooth cubic hypersurface in at least fourteen variables in characteristic zero, the stack of genus-zero stable maps of positive degree has terminal singularities in smooth charts. The degree and the number of markings are unrestricted. The coarse space has rational singularities. The proof bounds the dimensions of spaces of jets on partial smoothings of the source. A four-rowed Hessian minor controls the attachments on a nonconstant component, with multiplicities determined by the tangent rank. Several lines meeting a contracted subtree require a joint estimate. We obtain it from Cauchy minors on the tree and geometric ranks over a truncated polynomial ring. For an odd number of lines we bound a different projection of the space of multipliers for each omitted line.
\end{abstract}
\tableofcontents

\section{The theorem and the boundary problem}\label{intro}

Let $V$ be an $n$-dimensional vector space over an algebraically closed field $k$ of characteristic zero. Let $f\in\operatorname{Sym}^3 V^*$ define a smooth hypersurface $Y\subset\PP(V)$, and write $X$ for the affine cone. A stable map has degree $e$ with respect to $\OO_Y(1)$. Markings are ordered. We use the stack of stable maps in the sense of \cite{BM,FP}.

\begin{theorem}\label{main}
If $n\ge14$, $e\ge1$ and $b\ge0$, the stack $\MM_{0,b}(Y,e)$ is integral and locally a complete intersection of dimension
\[
                 (n-3)e+n-5+b .
\]
Its smooth charts have terminal singularities. Its coarse moduli space is integral with rational singularities.
\end{theorem}

Here terminality means terminality locally on a smooth atlas. It is invariant under smooth changes of atlas, as one sees from a resolution after smooth base change. The assertion on the coarse space allows for finite stabilizers. We make no claim of terminality for the coarse space, or of flatness over all prestable domains. In particular the theorem includes points at which arbitrarily many lines meet a single contracted component. A family in which this component and all of its nodes are fixed can have substantial excess dimension.

\subsection{Relation with earlier results}
The irreducibility and expected dimension of the unmarked space for every smooth cubic of dimension at least four are due to Coskun and Starr \cite[Theorem 1.1]{CS}. Kitagawa \cite[Theorem 1.1]{Kit} also treats irreducibility in positive characteristic different from two and three. For general hypersurfaces, Riedl and Yang \cite{RY} prove irreducibility and the complete intersection property in a wide degree range. The emphasis here is on the singularities at special maps, including maps to special cubics.

Starr \cite{Starr} proves canonicity results on the Kontsevich stack for general hypersurfaces under a bound involving the degree of the map. For arbitrary smooth hypersurfaces there is a different approach using estimates over finite fields, as in Browning and Vishe \cite{BV}, Browning and Sawin \cite{BS}, and Glas and Hase-Liu \cite{GH}. In particular \cite[Theorem 1]{GH} proves terminality for maps from \emph{smooth} curves under numerical conditions on the degrees, the genus and the number of variables. For a cubic, genus zero and $e\ge3$, the corresponding inequality there is $n>107$ in our convention. Their method uses jets and exponential sums. We use these tools for a system localized at the contracted part of the domain. The estimates for individual positive components will instead follow from linear sections and degenerations of binary forms.

The bridge from codimension estimates to terminality is supplied by the work of Musta\c{t}\u{a}, Ein--Musta\c{t}\u{a}--Yasuda and Ein--Musta\c{t}\u{a} \cite{Mus,EMY,EM}. We work in the smooth ambient space of tuples of sections and carry the boundary divisors through inversion of adjunction. This makes it possible to choose a different partial smoothing on each stratum of centres.

\subsection{Why the choice of smoothing matters}
Write $T$ for the symmetric trilinear polarization with $T(v,v,v)=f(v)$. At a point $[p]\in Y$ set
\[
 H_p=\ker T(p,p,-),\qquad r(p)=\rk\big(T(p,-,-)|_{H_p/kp}\big).
\]
A line with one endpoint fixed at $p$ has its other vector $q$ subject to
\begin{equation}\label{eqedge}
        T(p,p,q)=T(p,q,q)=f(q)=0.
\end{equation}
If $r(p)=0$, the middle equation is redundant after the first. At $r(p)=1$ it becomes a square, with a loss visible on jets even when the dimension at length one is correct. Such points cannot be discarded. For example, for the Fermat cubic a point supported on two coordinates with opposite cubes has rank zero.

First suppose the incoming vector of an entire group of lines is prescribed. Its codimension cannot be counted again for each outgoing line. Smoothing appropriate nodes produces new terms in the middle equations, coupling the directions on different lines. On a contracted tree the coefficients are values of rational functions with a single pole. Factors in their minors measure how far branches sharing a path have separated. One needs the joint contribution of these minors and the orders of the smoothing parameters.

There is a second difficulty. An outgoing line may itself carry many other attachments, and a nonconstant component can meet low rank points with high order in the jet parameter. For each positive component of degree $D$ we shall keep just the $D$ longest initial segments of outgoing evaluations at such points. A bound on the number of low rank points with suitable weights will account for the rest. It comes from excluding rational curves from the locus $r\le1$ by a vector bundle argument.

\subsection{Outline of the estimates}
A length $N$ jet uses $A=k[t]/(t^N)$. By the cost of a condition we mean its codimension in the specified space of jets. We recall dimension tools in Section~\ref{methods}. Sections~\ref{pair}--\ref{step} prove the estimate for \eqref{eqedge}, keeping track of the first two elementary divisors of the tangent quadratic. Section~\ref{low} controls low rank points along a map. Section~\ref{paths} explains the use of several evaluations on a single component. Section~\ref{binary} proves the extra estimates needed at maps with smooth source or just one node.

In Section~\ref{poles} we construct the partial smoothing associated to a group of outgoing lines. Sections~\ref{ranks}--\ref{fourier} bound its jets. The following table anticipates the resulting inequalities. Here $H$ is the sum of the lengths of the selected initial segments on the component or group. An incoming evaluation has been fixed and the loss $\eta$ for an individual line will be defined in \eqref{smithorders}.
\[
\begin{array}{lc}
\toprule
\text{Piece} &\text{Lower bound for cost}\\
\midrule
\text{One line}&3N+(n-8)H-\eta\\
\text{One component of degree }D\ge2&3DN+(n-12)H\\
\text{Group of }m\ge2\text{ lines}&3mN+(n-11)H\\
\bottomrule
\end{array}
\]
The last estimate includes varying parameters for the nodes inside the piece. Section~\ref{assembly} organizes the pieces so that the total outgoing loss from a component is at most twice its selected length. Section~\ref{conclude} restores the remaining node parameters and proves Theorem~\ref{main}.

\section{Jets, dimension comparisons and charts}\label{methods}

\subsection{Conventions}
Let $J_{N-1}S$ denote the scheme of maps $\operatorname{Spec}A\to S$. Its evaluation at $t=0$ will be called the centre. Thus $N=1$ gives $S$, and $N=2$ gives the tangent scheme. For $u\in A$, $\ord u$ is the $t$-adic order with $\ord 0=N$. For a vector use the minimum of its coordinate orders. A primitive vector has order zero. An equation of length $l$ requires vanishing modulo $t^l$, and length zero imposes no condition. Put $v_+=\max(v,0)$.

Costs can be added in a succession of projections if each estimate after the first holds on every relevant fibre. It suffices that it hold over geometric generic points of a finite constructible stratification. We use dimension of the underlying reduced space in the estimates. For a vector $x$ in $A^a$ the order stratum $\ord x=r$ costs $ar$. Writing $x=t^r y$, one can take a primitive lift $y$ of full length. Its last $r$ layers are free. For $r=N$ use all primitive lifts of zero. The dimension of the lift fibre is $ar$ also in this case. Thus after charging $ar$ one works on the full space of lifts with the shortened equations. Auxiliary stratifications of the lifts may be used before subtracting their common fibre dimension.

\begin{lemma}[Cones and initial equations]\label{cones}
For equations homogeneous in positive weights on an affine space the following comparisons hold.
\begin{enumerate}
\item Restricting to a graded linear subspace gives a lower bound for the original cost. Removing $a$ homogeneous scalar equations loses at most $a$ in cost.
\item In a family with the same positive grading, specialization of coefficients gives a lower bound for the cost on the generic fibre. This includes the operation of scaling variables and retaining terms of minimum auxiliary weight, provided the original positive grading is preserved.
\item For affine equations one may bound cost below by the cost of their highest parts in positive weights. Different equations may have different highest weights.
\end{enumerate}
\end{lemma}
\begin{proof}
All components of a cone contain the origin, so they meet every graded linear subspace and the zero set of any further homogeneous equations there. Use the dimension theorem for intersections. For the second assertion, take the projective family of directions and use properness, handling a zero-dimensional cone separately. Equivalently, replace each coordinate of weight $i$ by the $i$-th power of a new coordinate. This finite surjection makes the grading ordinary and preserves dimensions. After the same substitution the last assertion follows by closing each positive-dimensional component in projective space. Its hyperplane section at infinity has dimension one less and satisfies all the highest equations. The assertion is automatic for components of dimension zero when the highest equations have positive degree. In using this comparison we omit zero equations and treat a nonzero constant equation as an empty fibre.
\end{proof}

A related comparison for germs will be useful. At a fixed point $z$ of a smooth ambient variety, the jets centred at $z$ admit a contraction to the constant jet by $t\mapsto\lambda t$. In local coordinates their positive layers have weights $1,\ldots,N-1$. Consequently for a family of equations through the constant section, dimension in the general fibre at that jet is bounded by dimension there in the special fibre. This controls all components of the centred jets, since each contains the constant jet. The same reasoning applies to a closed subsystem invariant under the contraction. In particular a comparison of germs at $z$ can be used even when the chosen ordinary coordinate weights include zero. We shall specify the centres when making such a comparison.

\subsection{Contact estimates}\label{contact}
We record the versions of inversion of adjunction used below. If $M$ is smooth, $J$ a nonzero ideal and $W$ a closed subset of $V(J)$, then for $c>0$ and $\delta\ge0$ one has
\begin{align}
 \mld_W(M,J^c)\ge\delta
 \quad\Longleftrightarrow\quad&
 \codim_{J_{N-1}M}\{\gamma:\gamma(0)\in W,\ \gamma^*J=0\}
 \notag\\[-3pt]
 &\hspace{32mm}\ge cN+\delta\quad(N\ge1).
 \label{contactformula}
\end{align}
Here $J^c$ specifies the coefficient of the ideal in a pair. In the contact condition $\gamma$ has length $N$. This is the smooth case of \cite[Theorem 2.6]{EMY}. In this form one may also see the equivalence by taking a log resolution including the ideal of $W$. A divisor centred in $W$ has positive order on $J$, and arcs of contact one with its general point give the test at that order. Conversely the codimension formula for a contact component on a smooth variety gives the discrepancy bound for its divisorial valuation. With several ideals the corresponding sum of their weighted contact orders is used. Local formulations apply to locally closed strata after shrinking around them.

In particular, a divisor of log canonical threshold at least $\alpha$ imposes cost at least $\alpha l$ at contact length $l$. The converse follows by testing all lengths. These statements for a germ can be checked after an extension to complex numbers, using a finitely generated field of definition, or in local étale coordinates. All comparisons of finite lengths commute with algebraically closed field extension. We use resolution and the discrepancy tests in characteristic zero.

Suppose $u_1,\ldots,u_j$ are part of a smooth coordinate system, $S$ their common zero scheme and $W\subset S\cap V(J)$. Assume $J|_S$ is nonzero locally. Precise inversion of adjunction on smooth Cartier slices \cite{EMY,EM} gives
\[
 \mld_W(S,(J|_S)^c)
  =\mld_W\left(M,J^c\prod_{i=1}^j (u_i)\right).
\]
Indeed each new divisor cuts all the preceding ones transversely, so their restricted ideals are those of the same remaining coordinates. Removing the $j$ boundary factors increases the lower bound by at least $j$, since every valuation with centre in $W$ assigns each $u_i$ order at least one. By \eqref{contactformula} a cost $cN+\delta$ on the slice at every length thus gives $cN+\delta+j$ on $M$. Merely imposing $u_i(0)=0$ on a jet is quite different from working on the slice $u_i(t)=0$. The adjunction argument justifies the passage between them.

\subsection{The coefficient chart}\label{chart}
Consider the stack of marked prestable genus-zero curves with a line bundle $L$ of total degree $e$. Near a curve with specified nonnegative multidegree take a smooth chart and label the nodes and branches étale locally. The base is smooth, and the smoothing parameters of the nodes can be completed to a regular coordinate system. Indeed the local deformation at a node is $xy=u$. The local-to-global sequence for deformations of a nodal curve surjects onto the independent local deformations since the obstruction in degree two on the curve vanishes. Markings at distinct smooth points add smooth parameters. The obstruction to lifting a line bundle is in $H^2(\OO)$ and its infinitesimal deformations for fixed curve are in $H^1(\OO)=0$. Scalar automorphisms are included in the base stack. One can add auxiliary smooth points and frames in a smooth cover. For this description of nodal and stable-map deformations see \cite{DM,BM,FP}.

On a rational tree, $H^1(L^j)=0$ for $j=1,3$. Remove an end component and use the normalization sequence, observing that evaluation at its attaching point is surjective for a line bundle of nonnegative degree on a line. Induction gives the vanishing and $h^0(L^j)=je+1$. Hence the direct images of $L,L^3$ are vector bundles, compatible with base change. In the total space of the $n$-tuples of sections of $L$ take the open $M$ where the tuple generates the bundle and defines a stable map. In a local basis the cubic section yields
\begin{equation}\label{numrows}
                       c=3e+1
\end{equation}
equations with ideal $J$. The resulting zero scheme is a smooth chart of the stable-map stack. Indeed a map determines the bundle and the generating tuple by pulling back the hyperplane bundle and its coordinates, with isomorphisms of the bundle included. In these ambient charts the equations remain the actual cubic coefficient equations on all the node slices under consideration.

We use smooth changes of coordinates freely. On smooth pullback of relative dimension $h$, both the jet ambient dimension and the dimension of the pulled-back conditions increase by $Nh$. A closed stratum in the source stack need only be considered locally in such charts. There are finitely many tree types for fixed degree and markings. There are at most $e$ positive components, and stability bounds the number of contracted vertices by counting incident flags and marks. Inside a labelled stratum we can therefore take further finite stratifications by ranks at the centres.

\section{One quadratic on a smooth cubic}\label{pair}

A smooth cubic form in $d$ variables will mean a homogeneous cubic whose projective zero scheme is smooth of codimension one. The gradient gives a finite morphism of projective spaces. Indeed the partial derivatives have no common projective zero and the pullback of a hyperplane is ample. The affine gradient map is finite as well, by homogeneity and the absence of nonzero vectors with zero gradient. Two consequences used throughout are
\begin{enumerate}
\item the gradients of vectors in a linear subspace of dimension $a$ span a space of dimension at least $a$,
\item on a subspace of codimension $j$, the singular locus of the restricted cubic has affine dimension at most $j$, since its full gradients are in the annihilator of that subspace.
\end{enumerate}
In the second assertion the vanishing of all restricted partials defines the singular locus being measured. In particular a general linear section of dimension at most $d-2j$ in that subspace gives a smooth cubic, by avoidance and Bertini, whenever this bound is positive.

\subsection{Elementary threshold tests}
We shall use local coordinates on smooth germs. A quadratic of rank at least two has threshold one. It suffices to restrict to a nondegenerate pair, where the equation becomes $xy=0$. A smooth ternary cubic has threshold one at the vertex, by the blowup there, and is smooth elsewhere on its zero locus. A nonzero homogeneous cubic which is not proportional to a cube has threshold at least $1/2$. On a general two-space the linear factors have multiplicity at most two by Bertini applied to the reduced factors. The blowup at the origin separates them, and the exceptional divisor gives the bound $2/3$. The restriction inequalities used here follow from inversion of adjunction on successive smooth slices. At other points the homogeneous thresholds are at least those at zero, by dilation and openness of the locus of threshold greater than a given number.

The same tests apply to the lowest homogeneous term of a local equation, by semicontinuity of the log canonical threshold \cite{DK,Mus}. In the applications one may use algebraic étale coordinates and the family obtained by scaling about the point and dividing by the lowest power. Smooth equations can also be eliminated before applying such tests. In splitting off nonsingular quadratic variables we use the elementary local Morse lemma with parameters. Solve the equations of criticality in the nonsingular block, translate by the resulting section, and express the remaining dependence on this block as a quadratic with a symmetric matrix of functions invertible at the point. Completing squares and extracting unit square roots gives the desired coordinates étale locally. These operations also justify the corresponding complex analytic descriptions.

For fixed $g\in A$ the condition $z^2=g$ costs at least
\begin{equation}\label{sqrt}
                            N-\tfrac12\ord g .
\end{equation}
For order $j<N$ it is empty if $j$ is odd, and otherwise $z=t^{j/2}v$ with a unit root fixed up to sign through length $N-j$. For $g=0$ one needs order at least $\lceil N/2\rceil$. It follows that if $G(w)$ has threshold at least $1/2$, the equation $z^2+G(w)=0$ has threshold at least one. Stratify by $j=\min(N,\ord G(w))$ and add the cost $j/2$ on the base to \eqref{sqrt}. We use \eqref{contactformula} here and below also for germs by working in a suitable neighbourhood.

\begin{prop}\label{QConC}
Let $C$ be a smooth cubic in $d$ variables and let $Q$ be a nonzero homogeneous quadratic in these variables.
\begin{enumerate}
\item For $d\ge6$, the conditions $C=0$ of length $l$ and $Q=0$ of length $j$ cost at least $l+j/2$.
\item For $d\ge8$ and $\rk Q\ge2$, the two conditions of length $N$ cost at least $2N$.
\end{enumerate}
\end{prop}

\begin{proof}
We check the pertinent thresholds for $Q$ on the smooth punctured cubic and then the vertex. A few low ranks can be treated globally. For a nonzero linear functional $x$, the conditions on $C$ of length $l$ and on $x$ of length $a$ cost at least $l+a$. Indeed after restricting $x$ to order at least $a$, scale this coordinate to zero in the cubic. The hyperplane section of $C$ admits a smooth ternary section, so costs at least $l$. Lemma~\ref{cones} applies. For $\rk Q=1,2$ write $Q$ as the product of two linear forms, possibly proportional. One of them has order at least $\lceil j/2\rceil$, which gives the first assertion in these cases. For the second assertion with rank two, the radical of $Q$ contains a smooth ternary section of $C$ since $d-4\ge4$. Scale both complementary quadratic variables to zero, dividing the quadratic by the square of the parameter. The limit has disjoint equations of cost $N$ each.

Hence take rank at least three. We shall show that the restriction of $Q$ to $C=0$ away from the origin has threshold at least $\alpha$, where $\alpha=1/2$ in the first assertion and $\alpha=1$ in the second. Points of transverse intersection already satisfy the claim.

\smallskip
\noindent\emph{A nonzero quadratic differential.}
At a nonzero common zero $v$ with proportional nonzero gradients, multiply $Q$ by a scalar so that $F=C-Q$ has a critical point at $v$. Put $r=\rk d^2F_v$. As $d^2F_v(v,-)=dC_v$ and $dC_v(v)=0$, one has $r\ge2$. There is a useful relation between $F$ and the restriction of $Q$ to the projective cubic. Write the vector as $\rho$ times a point in a projective chart about $[v]$, with $\rho=1$ at $v$. On the chart use $u=C$ and remaining coordinates $y$. Dividing by $\rho^2$ gives
\[
 \rho C-Q
  =u\left(\rho-\frac{Q(u,y)-Q(0,y)}{u}\right)-Q(0,y).
\]
The parenthesis is a coordinate vanishing at the critical point, since the normal derivatives were matched. Thus $Q(0,y)$ has quadratic rank $r-2$. Moreover the cubic term on its Hessian kernel agrees up to sign and a linear isomorphism with $C$ on the kernel $K$ of $d^2 F_v$. Indeed the cubic term of $F$ in translated affine coordinates is $C$. Under a change of variables the extra terms from the Hessian vanish on its kernel, as do the extra terms from multiplying by a unit. The displayed nonsingular pair has zero kernel. This argument avoids any need to identify terms of higher order in different splittings.

If $r\ge4$, the residual quadratic rank is at least two, which suffices. For the half-threshold it suffices already that $r\ge3$. If $r=2$, the space $K$ has dimension $d-2$ and $C|_K$ has singular locus of affine dimension at most two. It is nonzero and cannot be a cube for $d\ge6$. For $d\ge8$ it has a smooth ternary section. Its cubic initial term therefore proves the required threshold in either range. Finally when $r=3$ and $d\ge8$, the dimension $d-3$ of $K$ is at least five and the singular locus has dimension at most three. The restricted cubic is again nonzero and cannot be a cube. Split the one residual square. The cubic on its kernel is unchanged since the translation in the square variable begins in order two. The remaining germ has threshold at least $1/2$, giving the full bound by \eqref{sqrt}. The radial coordinate is a smooth factor for the restriction of $Q$ to the punctured cone.

\smallskip
\noindent\emph{A zero quadratic differential.}
Here $v$ is in the radical of $Q$. Restricting the quadratic to the tangent hyperplane of the smooth cubic at $v$ lowers its rank by at most two. This gives the half-threshold in all remaining ranks, and the full threshold for rank at least four. The only case still to be considered is rank three with restricted rank one and $d\ge8$.

Write the quadratic as $xy+z^2$, with radical coordinates $w$. The tangent hyperplane contains the radical, since otherwise it surjects on the three-dimensional quotient and the rank does not drop. Its image in the quotient is a plane on which the quadratic is a square. Choosing a hyperbolic pair adapted to its null line gives this expression with tangent hyperplane $x=0$. Solve $C=0$ near $v$ as $x=X(y,z,w)$. On the cubic the function becomes
\[
                      z^2+yX(y,z,w).
\]
The critical equation in $z$ is $2z+yX_z=0$, so its solution has the form $z=yZ(y,w)$. On completing the square the residual function is $yB(y,w)$, with $B(0,w)=X(0,0,w)$. The latter is a unit times $C(0,0,0,w)$ because $C_x(v)$ is a unit. This cubic on the radical is nonzero and is not a cube by the same dimension bound $d-3\ge5$ and singular dimension at most three. Hence $B|_{y=0}$ has threshold at least $1/2$ at the chosen point. Inversion of adjunction on $y=0$ shows that
\[
                    (y=0)+\tfrac12(B=0)
\]
is log canonical there. In particular $yB$ has threshold at least $1/2$. Adding the square gives threshold one. This deals also with points where the restriction to the radical has singularities.

\smallskip
\noindent\emph{The vertex.}
Away from zero, inversion of adjunction on the smooth cubic now gives log canonicity of $(C=0)+\alpha(Q=0)$ near the common zeros. Where only one divisor is present the same bound follows from smoothness or the quadratic test. Blow up zero in the affine $d$-space. The strict transforms are locally products with the corresponding projective divisors, and the exceptional divisor is the zero section. Its coefficient in the log pullback is
\[
                         3+2\alpha-(d-1)\le1.
\]
The projective pair is log canonical by the punctured calculation, as may be seen by trivializing the radial torsor. Its product with a smooth line with the origin of coefficient one is log canonical by a product resolution. This proves log canonicity at the vertex as well. The contact inequalities prove both bounds.
\end{proof}

\section{Tangent matrices over the jet ring}\label{step}

For a primitive $p\in A\otimes V$ the covector $T(p,p,-)$ is primitive. Write $H_p$ for its free kernel, now over $A$, and put $D_p=T(p,-,-)|_{H_p}$. We allow $f(p)\ne0$. After a congruence a symmetric matrix over $A$ is diagonal with entries $t^s$, $0\le s\le N$, interpreting $t^N=0$. Indeed split off a vector whose self-pairing has the least entry valuation by polarization. This pivot divides all entries, so the other pairings with that vector can be killed. Units have square roots in $A$. Continuing gives the diagonal form with the Smith orders as exponents. Let
\begin{equation}\label{smithorders}
        a(p)\le h(p),\qquad \eta(p)=\frac{a(p)+h(p)}2
\end{equation}
denote the first two orders and their mean. These are unchanged by multiplying $p$ by a unit. For $p(0)$ on the cubic, $h>0$ is equivalent to $r(p(0))\le1$. At rank one $\eta=h/2$ and at rank zero $\eta\le h$.

\begin{prop}[Fixed preceding vector]\label{fixed}
For a smooth cubic in $n\ge10$ variables, fix a primitive $p$ of length $N$. The three equations \eqref{eqedge} in $q$ of lengths $l,u,v$ respectively cost at least
\[
                           l+u+v-\eta(p).
\]
If the first $c'$ vector coefficients of $q$ are prescribed, the cost on its remaining coefficients is at least $l+u+v-\eta(p)-6c'$.
\end{prop}
\begin{proof}
First take all three lengths equal to $N$. Solving the linear equation costs $N$ and leaves the hyperplane $H_p$. Restrict the other equations to a general free summand of dimension $d=n-2$ there. This is a lower bound for cost by Lemma~\ref{cones}. The constant cubic on the summand is smooth projectively, since $f$ on the constant hyperplane has at most finitely many projective singular points by the finite gradient map. A general hyperplane in it avoids these points and Bertini applies.

This choice can preserve the first two orders $a,h$. The least possible valuation of an entry on restriction is $a$ and that of a two-rowed minor on diagonal lifts is $a+h$ when $h<N$. Both are attained by retaining the corresponding two directions, so the conditions are open and nonempty. Here one can use power series lifts of the diagonal entries and change-of-basis matrix. Variations by $t^N$ in the entries change the minors only by multiples of $t^{N+a}$, so the assertion detects $h<N$ even if $a+h\ge N$. For $h=N$ the form factors through at most one diagonal coordinate and it suffices to retain the first order when it is finite.

In the resulting variables let $C_t$ denote the cubic on the summand. If $a=h<N$, divide the quadratic by $t^a$, giving a condition of length $N-a$, and specialize all coefficients to their constant terms by $t\mapsto\lambda t$. For $\lambda\ne0$ the corresponding substitution on jet variables is invertible. All equations are homogeneous in the variables of the summand. The limiting quadratic has rank at least two and $C_0$ is smooth. Proposition~\ref{QConC} and removal of $a$ scalar equations give cost at least $2N-a$. If $a=h=N$ the cubic alone costs $N$ by the same specialization and a smooth ternary section.

Suppose $a<h$. In diagonal coordinates write the quadratic as
\[
                   t^a x^2+t^h Q'_t(y).
\]
For $h<N$, $Q'_0\ne0$. Change the coefficient parameter to $\lambda^2t$ and replace $x$ by $\lambda^{h-a}x$. Dividing the quadratic by $\lambda^{2h}$ gives in the limit
\[
             t^a x^2+t^h Q'_0(y),\qquad C_0(0,y).
\]
For $h=N$ use zero as the second term. For nonzero $\lambda$ the change on all jet variables induced by the parameter substitution, followed by an invertible scaling, identifies the systems. The comparison again uses ordinary homogeneity. The cubic in $y$ admits a smooth section in $d-2\ge6$ variables by finiteness of the gradient of $C_0$. A general such section keeps the nonzero quadratic when present.

Let $j$ be the order of $Q'_0(y)$ capped at $N-h$, taking $j=0$ when $h=N$. The cost on $y$ is at least $N+j/2$ by Proposition~\ref{QConC} and restriction to the section. Here we enlarge the stratum to order at least $j$ before making the restriction. In $x$ use \eqref{sqrt} after dividing by $t^a$. This costs at least
\[
                       N-a-(h-a+j)/2 .
\]
Their sum is $2N-\eta(p)$, proving the full-length estimate.

For arbitrary lengths remove the excess scalar equations in the homogeneous system. Finally write $q=q_{<c'}+t^{c'}w$ with full lifts of $w$. In the scalar equations keep the highest homogeneous parts in $w$ at layers where these have degrees one, two and three respectively, dropping the earlier layers. They give the same system with lengths $(l-c')_+,(u-2c')_+,(v-3c')_+$. Identically vanishing parts may be discarded. Lemma~\ref{cones} gives the stated loss, and unused lift coordinates are free.
\end{proof}

\subsection{The dimension of initial segments}
Write $D_j^{\rm ev}$ for the closure of the possible length-$j$ truncations of primitive vectors with second order at least $j$. This condition is evaluated modulo $t^j$. For $j=0$ take a point. The closure is invariant under dilation of $t$ and multiplication of a vector by any unit of the truncated ring.

\begin{lemma}\label{ev}
One has $\dim D_j^{\rm ev}\le2j$. A primitive vector with $h(p)=h$ subject to $f(p)=0$ of length $l$ costs at least $l+(n-3)h$.
\end{lemma}
\begin{proof}
Take $j>0$ and fix a Smith stratum for $D_p$ at length $j$. The forms with given orders constitute a single congruence orbit. Its tangent vectors are obtained by differentiating changes of basis since the algebraic group acts separably in characteristic zero. Every such variation vanishes on pairs in the radical. We may trivialize $H_p$ regularly by using a unit entry of its defining covector. At a point of the stratum choose a free radical summand of dimension $n-2$ and fix its coordinates in this frame. Let $K$ be its reduction, $p_*=p(0)$ and $H=H_{p_*}$.

For $v\in K$ write $T(p_*,v,-)=c(v)T(p_*,p_*,-)$. On differentiating the moving hyperplane and the restricted form, the constant-layer derivative on $v,w\in K$ in direction $\delta$ is
\begin{equation}\label{moving}
 T(\delta,v,w)-2c(w)T(p_*,\delta,v)-2c(v)T(p_*,\delta,w).
\end{equation}
If $f(p_*)\ne0$, evaluation at $p_*$ gives $c=0$, and the gradients on $K$ span at least $\dim K$ dimensions. Otherwise restrict first to $\delta\in H$. The correction terms vanish and the first term factors through the projection of $K$ along $kp_*$ to a complement inside $H$. Denote its image by $K'$. For nonzero $v$ in this image its gradient does not vanish on $H$. Indeed $v$ is in the radical of the tangent form, so if its gradient also annihilated $H$, every point on the line through $p_*,v$ would have the same projective gradient. This contradicts finiteness.

Consequently the projected gradients span at least $\dim K'$ dimensions by the base-point-free quadratic system on $\PP(K')$. If the projection loses a dimension, then $p_*\in K$, and the pair $(p_*,p_*)$ in \eqref{moving} gives $-3T(p_*,p_*,\delta)$, supplying the missing independent condition. The rank is thus at least $n-2$.

In layer $i$ the linear restrictions on the variation of that layer, once earlier variations are fixed, have this same diagonal block. This follows by multiplying series in the chosen frame, keeping the radical vectors fixed in frame coordinates at the point of differentiation. The tangent codimension on the stratum is at least $(n-2)j$. The finitely many strata give the asserted dimension also on taking closure. For the final assertion the first $h$ layers cost at least $(n-2)h$. Once they are fixed, the remaining cubic conditions cost at least $(l-h)_+$ by smooth lifting at a primitive vector, using smoothness also at the first layer if $h=0$. This implies the claim.
\end{proof}

\begin{lemma}[Full matrix]\label{full}
For a smooth cubic in $d$ variables with polarization $P$, the locus of vectors $u$ for which $P(u,-,-)$ has Smith orders $s_1,\ldots,s_d$ at length $N$ costs at least $\sum s_i$.
\end{lemma}
\begin{proof}
Reduce successively to length $j+1$ for $0\le j<N$. The diagonal directions with $s_i>j$ give a free radical summand there. Differentiate the appropriate congruence orbit as above. At layer $j$ the restrictions on the current variation after earlier ones are fixed have rank at least $\#\{i:s_i>j\}$, by the span of the gradients on the reduction of this summand. There is no moving hyperplane in this calculation. Summing the triangular ranks proves the lemma, including zero vectors.
\end{proof}

\section{Low tangent rank along rational curves}\label{low}

Let $\gamma:Y\to\PP(V^*)$ be the Gauss map. By restriction of the projective gradient it is finite onto its image. Its differential at $[p]$ has rank $r(p)$, as follows by differentiating the gradient modulo its value. For every $a$ the reduced locus $r\le a$ has dimension at most $a$. Indeed on any irreducible component the induced finite map to its image is generically separable and hence the differential has rank at least the dimension at a general point. In particular rank zero occurs at finitely many points. The dimension-one possibility at rank one requires more information.

\begin{prop}\label{norational}
No nonconstant morphism from a smooth rational projective curve to $Y$ has image in the locus $r\le1$. If a genus-one curve maps nontrivially into that locus, its image is a smooth plane cubic in a three-dimensional direct summand of $f$.
\end{prop}
\begin{proof}
Let $g:B\to Y$ be a nonconstant map from a smooth connected projective curve of genus $g_B$ with image in the indicated locus. Put $L=g^*\OO_Y(1)$ and $D=\deg L$. Write $p$ for a local generator of the tautological subbundle $L^{-1}$ of the trivial $V$-bundle. The full matrix $T(p,-,-)$ has rank $r(p)+2$ since the isotropic vector $p$ pairs nontrivially with a transverse vector and the residual form is the tangent form. Its generic rank along $B$ is three. The kernel sheaf $\mathcal K$ of the resulting map to $V^*\otimes L$ is a subbundle of rank $s=n-3$ with locally free quotient, since the quotient is torsion free on a smooth curve. Its fibre lies in the pointwise kernel even where that kernel jumps.

Let $\mathcal E$ be the saturated rank-two subbundle spanned generically by $p$ and a local derivative $p'$. The map
\[
 L^{-1}\otimes T_B\longrightarrow\mathcal E/L^{-1}
\]
is nonzero by separability. Thus $\deg\mathcal E\ge-2D+2-2g_B$. The gradient of $p$ annihilates $\mathcal E$ by the cubic identity and its derivative, giving a subbundle $L^{-2}\subset\mathcal E^\perp$. The quotient
\[
 \mathcal M=\mathcal E^\perp/L^{-2}
 \quad\text{has rank }s,\qquad
 \deg\mathcal M=\deg\mathcal E+2D\ge2-2g_B.
\]
Here orthogonality refers to the natural pairing with the trivial dual bundle.

The quadratic map $v\mapsto T(v,v,-)$ on $\mathcal K$ takes values in $\mathcal E^\perp$. The evaluation on $p$ vanishes by the kernel property, and differentiating $T(p,v,v)=0$ along a section gives $T(p',v,v)=0$ because the terms with $v'$ vanish. The identities extend by saturation. Its projection to $\mathcal M$ has no nonzero fibrewise zero. Otherwise a nonzero $v$ in a kernel fibre has gradient proportional to that of $p$. The vectors are independent since $T(p,p,-)\ne0$, and $T(p,v,-)=0$ forces the entire projective line to have the same gradient image, impossible.

With projective bundles of lines, we obtain a morphism
\[
       \Phi:\PP(\mathcal K)\longrightarrow\PP(\mathcal M),
                \qquad \Phi^*\OO(1)=\OO(2).
\]
It is finite and surjective on each fibre, by ampleness and equal dimensions, and finite globally by properness. Its degree is $2^{s-1}$ by restriction to the generic fibre. For a rank-$s$ bundle $E$ on a curve the top power of the hyperplane class integrates to $-\deg E$ in this convention, by the projective bundle formula \cite{Fulton}. Thus
\[
             -2^s\deg\mathcal K=-2^{s-1}\deg\mathcal M.
\]
But $\deg\mathcal K\le0$ since $\mathcal K$ is a subbundle of a trivial bundle. This excludes $g_B=0$.

For $g_B=1$ equality forces $\deg\mathcal K=0$. Its classifying map to a Grassmannian is constant by the Plücker polarization. Let $K$ be that constant subspace and $U$ the linear span of the image curve in vector coordinates. Then $T(U,K,V)=0$, so $U\cap K=0$ by smoothness. Hence $\dim U\le3$. A line as image has just been excluded, as its own normalization would be rational. Therefore $V=U\oplus K$ with $\dim U=3$. There are no mixed terms in $f$ for this decomposition. Both restrictions are smooth projectively by smoothness of $f$, and the image is the plane cubic cut out on $\PP(U)$.
\end{proof}

\begin{cor}\label{weight}
Let $g:\PP^1\to Y$ have degree $D>0$. At distinct points $z_j$ where $r(g(z_j))\le1$ assign weight $w_j=1$ for rank zero and $w_j=1/2$ for rank one. Then
\[
                          \sum_j w_j\le2D .
\]
For nonnegative lengths $h_j$, let $H_D$ be the sum of the $D$ largest, padding with zeros. Then $\sum_j w_jh_j\le 2H_D$.
\end{cor}
\begin{proof}
By Proposition~\ref{norational} some four-rowed minor of the full matrix is a nonzero section of $\OO(4D)$ along the map. At rank zero the full rank is two, so the minor vanishes at least twice by multilinearity in the columns. At rank one it vanishes at least once. This proves the first bound, including for multiple covers. For the second, order the lengths decreasingly. Weights bounded by one with total at most $2D$ give a weighted sum at most the sum of the first $2D$ lengths, which is at most twice the sum of the first $D$.
\end{proof}

\begin{example}
Take $f=f_1(u)+f_2(v)$ with $f_1$ smooth in three variables and $f_2$ smooth on its summand. The plane cubic $f_1=0$ in $v=0$ has full Hessian rank at most three, hence tangent rank at most one. It illustrates why finiteness of rank zero alone would give insufficient control over attachments. The proof of Corollary~\ref{weight} uses the genus of the source before counting the zeros of a single minor.
\end{example}

\section{Positive components and simultaneous evaluations}\label{paths}

Consider an affine binary tuple $x(s)=\sum_{i=0}^D s^i x_i$ over $A$. The coefficients of $f(x(s))$ give $3D+1$ rows of length $N$. We begin with an estimate allowing arbitrary vector coefficients, including tuples with common zeros at the centre.

\subsection{A chain of polar equations}
Give $x_i$ auxiliary weight $i^2$ and retain minimum weight in each row. For a fixed sum of three indices the minimizing triple is the balanced one, since moving one unit from a larger index to one at least two smaller decreases the weight. The resulting system, up to invertible constants, has $f(x_i)$ at every vertex and the two polar equations
\begin{equation}\label{path}
       T(x_i,x_i,x_{i+1})=T(x_i,x_{i+1},x_{i+1})=0
                    \qquad(0\le i<D)
\end{equation}
on successive edges. Lemma~\ref{cones} applies with ordinary degree if all coefficients vary, or positive weights $i$ on $x_i$ for $i>0$ if $x_0$ is fixed and the constant row is removed. Any homogeneous order conditions on the vertices, and conical centre conditions on individual endpoints, are preserved.

Stratify by $x_i=t^{r_i}p_i$ with primitive lifts $p_i$ and $h_i=h(p_i)$. The vertex lengths become $(N-3r_i)_+$, the lengths on the edge $i,j$ become $(N-2r_i-r_j)_+$ and $(N-r_i-2r_j)_+$. For a free starting vertex the cost beyond its shortened cubic length is at least $(n-3)h_i$ by Lemma~\ref{ev}. For a directed edge $i\to j$, once $p_i$ is fixed, the gain beyond its two shortened polar lengths and the shortened cubic length of $j$ is at least
\begin{equation}\label{edgegain}
              (n-2)h_j-6h_j-\eta(p_i)
                    \ge (n-8)h_j-h_i .
\end{equation}
Indeed the prefix through length $h_j$ costs at least $(n-2)h_j$ by Lemma~\ref{ev}, and Proposition~\ref{fixed} controls the rest. Neither argument requires $p_i$ to satisfy a cubic equation at its centre. In particular a cubic length shortened to zero causes no problem.

For the free path oriented from vertex zero, the order $r_i$ costs $nr_i$ and shortens lengths by at most $3r_i$ for the cubic and $3r_i$ for each incident edge. Thus, for $D\ge1$, the total cost is at least
\begin{align}
 (3D+1)N
 &+(n-6)(r_0+r_D)+(n-9)\sum_{0<i<D}r_i \notag\\
 &+(n-4)h_0+(n-9)\sum_{0<i<D}h_i+(n-8)h_D.
 \label{freepath}
\end{align}
The sums over the internal vertices may be empty. With a fixed primitive initial vector of $h_0=0$, omit its row and all its gains. Equivalently the cost on the remaining vectors is bounded below by $3DN$ with the same other gains. For a general prescribed primitive vector the first edge incurs at most $\eta(p_0)$ loss. We shall remove even this loss for $D\ge2$.

\subsection{Forcing orders by interpolation}

\begin{prop}\label{positive}
Assume $n\ge14$. Fix a primitive $p$ satisfying $f(p)=0$ in $A$ at an incoming section of $\PP^1_A$. At up to $D$ other sections, disjoint from each other and the first modulo $t$, require the vector evaluations in given frames to lie through lengths $a_j$ in $D_{a_j}^{\rm ev}$. Put $H=\sum a_j$. With $D$ remaining vector coefficients free, the cost of the cubic and these requirements is at least
\[
 \begin{cases}
  3N-\eta(p)+(n-8)H,&D=1,\\
  3DN+(n-12)H,&D\ge2.
 \end{cases}
\]
The bound is uniform in the prescribed sections, frames and incoming jet.
\end{prop}
\begin{proof}
For $D=1$ use the evaluations at the two sections as coordinates, choosing an arbitrary second section if needed. In these coordinates the polarized equations are \eqref{eqedge}, up to units and invertible row changes. Prescribing an actual prefix of length $a$ costs $na$ in vector coordinates, its choices have dimension at most $2a$, and the equations on the remaining coordinates lose at most $6a$ in addition to $\eta(p)$. This proves the first case.

For $D\ge2$ choose a source coordinate so the incoming section is zero, the others are finite units $s_j$, and write
\[
                        x(s)=p+\sum_{i=1}^D s^ix_i .
\]
Choose actual prefixes, absorbing frame changes into their values. Pad their lengths to $D$ by zeros and order them decreasingly. Use the positive weights $i$ on all coefficients of $x_i$, so each nonconstant cubic row is weighted homogeneous. We claim that taking \emph{highest} weighted parts of suitable linear combinations of the evaluation equations imposes
\begin{equation}\label{prefixord}
 \ord x_i\ge b_i,\qquad b_i=a_{D+1-i},
       \qquad 0\le b_1\le\cdots\le b_D .
\end{equation}
At layer $l$ let $m_l$ be the number of active lengths $a_j>l$. The evaluation matrix on the last $m_l$ indices at that layer is a Vandermonde matrix times invertible diagonal factors since the reductions of the $s_j$ are distinct nonzero numbers. Solve for those indices. Terms from earlier layers can be reduced by the earlier solved equations, and their remaining indices are at most $D-m_l$ since the earlier active sets were at least as large. Thus the single highest term in each solved equation is its indicated coefficient. This proves \eqref{prefixord}, including when positions move with $t$. Lemma~\ref{cones} bounds dimension by that of the unchanged cubic rows and these order conditions.

At this stage specialize $p(t)$ to $p(0)$ via $t\mapsto\lambda t$. The positive grading remains and the order conditions are invariant. If $r(p(0))\ge2$, use the fixed initial path bound following \eqref{freepath}. It gives at least $3DN+(n-9)\sum b_i$, which suffices. Assume henceforth that $r(p(0))\le1$ and write $p$ for the constant vector.

Choose $E$ complementary to $kp$ in $H_p$ and let $K$ be the radical of the tangent quadratic on $E$. There is a subspace $U\subset K$ of dimension $d=n-4$ on which $C=f|_U$ is smooth. In fact the singular points of $f|_K$ have full projective gradients in the annihilator of $kp+K$, a projective space of dimension $r(p)$. They avoid $[df_p]$ by the line argument in Lemma~\ref{ev}. Since this is a projective image under a finite map, there are no such points for rank zero and at most finitely many for rank one. Bertini gives the stated section.

Use now the minimum auxiliary weights $\omega_i=(\max(0,i-2))^2$. For sums one through six the initial rows are exactly those of $p+s x_1+s^2x_2$. Beyond six any index less than two can be increased at the expense of a larger index above two with strict decrease of weight. On indices at least two the weights are strictly convex. Thus the remaining rows are the chain starting at $x_2$, with its vertex cubic already counted.

Restrict $x_1,x_2$ to $U$ plus a single direction transverse to $H_p$. This restriction gives a lower bound for cost. Enlarge the restricted problem by imposing \eqref{prefixord} on just the $U$ coordinates of these two vectors. The first row forces the transverse coordinate of $x_1$ to vanish, and the second does the same for $x_2$ because the tangent quadratic vanishes on $U$. This costs $2N$. The next four rows, with $P$ polarizing $C$, are
\[
          C(x_1),\quad P(x_1,x_1,x_2),\quad
          P(x_1,x_2,x_2),\quad C(x_2).
\]
The edge from $x_2$ to $x_3$ still uses the original $f$.

We justify the simultaneous estimates at $x_2$. Extract orders as above, taking $p_1,p_2$ in $U$, and let $h$ be the greater of the second orders for $p_2$ with respect to $C$ and $f$. Modulo $t^h$ the full symmetric matrix of $C$ at $p_2$ has at most three nonzero diagonal entries in Smith form. For the form attaining $h$, restriction to its gradient hyperplane has at most one such entry. Adjoining the missing row and column gives a sum of at most three matrices of rank at most one in the sense of outer products. Restriction to $U$ preserves this factorization. Over the principal ideal ring the image of the resulting map lies in a module generated by three elements and needs at most three generators itself, by lifting submodules to a free module over the discrete valuation ring. This proves the assertion about the diagonal entries.

By Lemma~\ref{full} the prefix of $p_2$ of length $h$ therefore costs at least $(d-3)h$. The remaining shortened cubic costs at least $(N-3r_2)_+-h$ more, by smoothness at a primitive vector. The gain $(d-4)h$ covers both the loss of at most $h$ in applying Proposition~\ref{fixed} for $C$ towards $p_1$ and the possible loss of at most $h$ for $f$ towards $p_3$. We have $d\ge10$ here. Later vertices use \eqref{edgegain} unchanged. There is no outgoing loss at $p_2$ when $D=2$.

The four rows in the two vectors lose at most $6r_1+6r_2$ in shortened lengths. If $D\ge3$ the outward edge loses at most another $3r_2$ on account of $x_2$. The order conditions themselves cost $dr_i$ on the first two vectors and $nr_i$ later. Consequently the coefficients of the gains on $r_1,\ldots,r_D$ beyond $3DN$ are at least
\[
\begin{array}{cl}
 D=2 & n-10,\ n-10,\\
 D\ge3 & n-10,\ n-13,\ \underbrace{n-9,\ldots,n-9}_{D-3},\ n-6 .
\end{array}
\]
They are positive. Replacing $r_i$ by $b_i$ gives at least $(n-10)H$, since $4b_D\ge3b_2$ offsets the second coefficient's deficit. These costs include the order restrictions for the chosen prefixes. Allowing the actual prefixes to vary adds at most $2H$ dimensions, proving the bound.
\end{proof}

\begin{remark}
In particular with no further evaluations the nonconstant equations at a fixed incoming vector have full cost $3DN$ for every $D\ge2$. A pure path beginning at a rank-zero point would already lose an entire length in the first quadratic. Keeping the first two vectors together moves the estimate to a smooth cubic section and avoids this loss. The distinction between a component of degree two and two separate degree-one components matters even for an incoming vector constant in $t$.
\end{remark}

\section{Smooth domains and a single node}\label{binary}

In this section $n\ge14$. We prove quantitative bounds for singular centres. It will suffice throughout to count the locus where the differential of the coefficient equations fails to have full row rank. Using the rank condition avoids assuming in advance that the zero scheme is a complete intersection.

\subsection{Lines through a point with general tangent data}
Call $[p]\in Y$ good if all points of its Gauss fibre have tangent rank at least six. The exceptional set is closed of dimension at most five by the finiteness and separability argument of Section~\ref{low}, applied first to the rank-at-most-five locus and then taking the inverse image of its image. In particular a general point of any divisor in $Y$ is good.

\begin{lemma}\label{good}
For a good point with lift $p$, the affine scheme $I_p$ of vectors satisfying \eqref{eqedge} is integral and spans $H_p$. Its length-$N$ jets are integral of codimension $3N$.
\end{lemma}
\begin{proof}
Write $H_p=kp\oplus E$ and $q=zp+v$. On this hyperplane $f(q)=3zQ(v)+C(v)$ with $Q=T(p,-,-)|_E$ as a quadratic and $C=f|_E$. Thus $I_p$ is a line times the affine intersection $B=(Q=C=0)$ in the $(n-2)$-space $E$. The quadric has rank at least six. It is irreducible and cannot divide $C$, since otherwise the hypersurface $3zQ+C=0$ in the projective tangent hyperplane would be singular along a positive-dimensional locus where both factors vanish. Its singular points belong to the finite Gauss fibre. So $B$ is a complete intersection.

At a nonzero singular point $v$ of $B$ at least one equation is smooth. In fact if $dQ(v)=0$ then $dC(v)\ne0$, by the line argument in Lemma~\ref{ev}. The remaining quadratic on the tangent hyperplane to $C$ has rank at least four. If $dQ(v)\ne0$, write $dC(v)=-3z'dQ(v)$ for the unique scalar $z'$. Then $[z'p+v]$ is a singular point of the same tangent section, and its tangent rank is at least six. In a projective chart normalizing a nonzero coordinate of $v$, use $Q$ as a coordinate $u$. The equation becomes $3zu+C(u,y)$. Translating $z$ absorbs the part of $C$ divisible by $u$ and splits off a nonsingular quadratic pair. The remaining equation $C(0,y)$ on $Q=0$ therefore has quadratic rank at least four. The radial coordinate adds a smooth factor.

Thus locally at every nonzero singular point one equation is smooth and after eliminating it the other takes the form
\[
                   y_1^2+\cdots+y_4^2+G(w).
\]
At a singular centre all four displayed variables vanish. Fix $w$ and put $y=t y'$. This costs four, followed by at least $(N-2)_+$ on $y'$ by the highest homogeneous parts of the translated equations. A nonsingular quadratic in four variables costs the full length as in Section~\ref{pair}. Together with the smooth equation we get cost at least $2N+2$. At smooth centres the cost is $2N$.

At centre zero extract order $r\ge1$ from the vector. The remaining lengths are $(N-2r)_+,(N-3r)_+$. Induct on $N$, bounding from below by using the full intersection at common length $(N-2r)_+$ and deleting the extra homogeneous cubic coefficients. At length zero the cost is zero. We obtain cost at least
\[
          (n-2)r+(N-2r)_++(N-3r)_+\ge 2N+2r.
\]
This proves the estimates for all lengths. At length one normality follows from the complete intersection property and the singular codimension bound. The cone is connected, so it is integral. Every jet component has at least the expected dimension by the number of equations. Hence there are no components supported over singular centres. Above the smooth locus the jets form a smooth irreducible space of the expected dimension, by smooth coordinates. The jet schemes are complete intersections and generically reduced, hence integral. Finally the homogeneous radical ideal of $B$ is generated in degrees two and three, and contains no nonzero linear form. This proves the span assertion.
\end{proof}

\begin{cor}\label{strict}
Let $p(t)$ be a primitive vector with good centre $p$. If $W$ is a closed cone with $I_p\not\subset W$, then \eqref{eqedge} at $p(t)$ of full lengths, together with $q(0)\in W$, cost at least $3N+1$ in $q$.
\end{cor}
\begin{proof}
Specialize $p(t)$ to $p$ by dilation of $t$. The cone condition is preserved, and the equations are homogeneous in $q$. At the constant vector the jets are those of Lemma~\ref{good}. The centre condition is proper since there are constant jets at every point. The result follows by Lemma~\ref{cones}.
\end{proof}

\subsection{Two endpoints in the same divisor}

\begin{lemma}\label{divisor}
Let $D_0\subset Y$ be a prime divisor and $\widehat D_0$ its affine cone. For $D\ge1$, imposing $x_0(0),x_D(0)\in\widehat D_0$ together with the $3D+1$ cubic coefficient equations costs at least $(3D+1)N+2$.
\end{lemma}
\begin{proof}
Pass to the path of \eqref{path}. If any $r_i$ or $h_i$ is positive, \eqref{freepath} already suffices. In the remaining case every vertex has centre in the punctured cone and every edge has full lengths. The starting vector costs $N+1$ by smoothness of the punctured cone and the divisor condition. It costs at least $N+2$ unless the centre projects to a good smooth point of $D_0$, by the dimension bound on the exceptional set and generic smoothness of $D_0$. In the former case all remaining edges cost at least $3N$ each.

Starting at a good smooth point of the divisor we need one further unit. Let $W$ be the union of $\widehat D_0$ and the cone over the exceptional set of points of $Y$ which are not good. The incident scheme of a lift $p$ of the starting point is not contained in $W$. Indeed it contains $p$ and is irreducible, so containment would imply $I_p\subset\widehat D_0$. For every $q\in I_p$ the line $p+\lambda q$ lies in $I_p$ by polarization. The tangent space to $\widehat D_0$ at $p$ would then contain the span $H_p$ of $I_p$, which is impossible. For a later vertex $p$ outside $W$, the fact that $p\in I_p$ alone ensures noncontainment.

There is a first index $i\ge1$ whose centre lies in $W$, since the final centre does. At the preceding vertex Corollary~\ref{strict} gives one extra unit on that edge. Other edges have their full lower bounds. Stratifying by the first such index and adding the costs proves the assertion.
\end{proof}

\subsection{The differential on binary tuples}
Write $Z_D$ for the full affine coefficient scheme of binary tuples of degree $D$ with values in $X$. For a tuple $x$ without common zeros giving a map $g:\PP^1\to Y$, let $E_x$ be the kernel in the first of the exact sequences
\begin{align}
 0\to E_x\longrightarrow\OO(D)^n
       &\xrightarrow{df_x}\OO(3D)\longrightarrow0,\notag\\
 0\to\OO\longrightarrow E_x
       &\longrightarrow g^*T_Y\longrightarrow0 .
 \label{freeexact}
\end{align}
The first is exact by smoothness and the second follows from the Euler sequence and the tangent sequence. We call $g$ free if $g^*T_Y$ is generated by global sections. By splitting bundles on the projective line \cite{Groth}, this means all its summands have nonnegative degree, equivalently $H^1(g^*T_Y(-1))=0$. In this case $H^1(E_x)=H^1(E_x(-1))=0$, so the coefficient differential is surjective and the evaluation to the punctured cone is smooth at the tuple. The latter follows by evaluation of sections of $E_x$ at the marked point. Constant maps are free.

For each fixed degree the nonfree locus on tuples without common zeros evaluates at any fixed source point into a proper closed subset of $Y$, in the sense of containment. Indeed freeness is open by semicontinuity. If an irreducible component of the reduced nonfree locus dominated $Y$ under evaluation, generic smoothness in characteristic zero would make evaluation on tangent vectors surjective at a general smooth point of that component. Variations of a tuple as a map give sections of $g^*T_Y$. Surjectivity at one source point precludes every negative summand, a contradiction. There are only finitely many components. Furthermore each component is invariant under $\mathrm{GL}_2$ by connectedness, since the closure of the action on it in this locus is irreducible and contains it. Thus the closure of its image is the same for both coordinate endpoints.

\begin{prop}\label{binaryprop}
For $D\ge1$, $Z_D$ is an integral complete intersection and its jets of length $N$ cost $(3D+1)N$. Jets over the locus of deficient row rank cost at least $(3D+1)N+2$.
\end{prop}
\begin{proof}
The basic lower bound is \eqref{freepath} and the equation count gives the opposite inequality. If the centre has a common zero at a specified source point, move it to the initial endpoint. The path has $r_0\ge1$, giving at least $n-6$ additional conditions. Allowing the source point to vary loses at most one, leaving more than two.

On tuples without common zeros every deficient centre is nonfree. Use the preceding paragraph on each nonfree component. If the common image closure has codimension one, use Lemma~\ref{divisor}. If its codimension is higher, impose just its initial endpoint condition. This closed cone condition survives the path degeneration. Positive orders already suffice, and otherwise smooth lifting at the nonzero initial vertex gives the additional codimension while all edges have full cost. The estimate follows.

At length one the equation count gives a complete intersection with deficient locus of codimension at least two. It is normal by Serre's criterion, and the homogeneous cone is connected. This proves integrality.
\end{proof}

\begin{prop}[One node]\label{node}
On a fixed source with two rational components joined at one node, of degrees $D_1,D_2\ge0$ with sum $e>0$, take the open of tuples without common zeros in the coefficient space. The $3e+1$ equations cost at least $(3e+1)N$ on jets. Over the deficient locus for the fixed source they cost at least $(3e+1)N+1$.
\end{prop}
\begin{proof}
In compatible frames let $p(t)$ be the common primitive node vector. It costs at least $N+(n-3)h$ by Lemma~\ref{ev}, where $h=h(p)$. The tuples outward from it cost at least $3D_i N-h$ on a positive component by Proposition~\ref{positive}, and a constant component adds no equations. For $h>0$ this suffices with excess at least $(n-5)h$.

When $h=0$ the component estimates have no loss. If both maps are free the fixed-source system has full row rank. Indeed each tuple scheme is smooth of the expected dimension and evaluation on it is smooth over the punctured cone by \eqref{freeexact}. Their fibre product identifies the tuples at the node and counts the common cubic only once. The dimensions therefore give the requisite rank. At deficient centres at least one map is nonfree, putting the node evaluation in a proper closed subset as above. This costs at least one beyond the cubic on the primitive vector and proves the assertion.
\end{proof}

These estimates apply on the corresponding source strata after smooth changes of frames and coordinates, since markings in distinct smooth positions are free. In the one-node case the deficiency of the full coefficient differential implies deficiency on the one-node slice, where each pointed component can be trivialized with the attaching point prescribed. We return to the smoothing of this node in Section~\ref{conclude}.

\section{A contracted subtree and its pole coordinates}\label{poles}

\subsection{The local problem}
Consider a connected tree of contracted components with a distinguished incoming smooth point $o$ and $m\ge2$ attached lines. Keep only the contracted vertices and edges spanned by the paths from $o$ to the lines, treating other attachments as marked sections. The root is the vertex carrying $o$. We allow all the edges of this piece to smooth. Write $\tau_i$ for the smoothing parameter of the edge to line $i$ and $\sigma_e$ for the parameter of any internal edge of the contracted part. These are independent coordinates on the smooth base. The symbol $e$ in $\sigma_e$ is a local edge index.

The incoming vector $p(t)$ in a specified frame at $o$ is fixed, primitive and satisfies $f(p(t))=0$. Assume $r(p(0))=0$ or $1$. The $m$ remaining vector coefficients and the smooth base are free. On each line designate at most one further attachment and require its evaluation to length $a_i$ to lie in $D^{\rm ev}_{a_i}$, setting $a_i=0$ if none is chosen. Write $H=\sum a_i$. We will prove the following bound over centres of the indicated type.

\begin{prop}\label{group}
Under the preceding assumptions, for $n\ge14$ the cost of the cubic equations and the evaluation requirements, including the variation of the smooth base, is at least
\begin{equation}\label{groupbound}
                          3mN+(n-11)H .
\end{equation}
\end{prop}

All nodes of the piece are present at the centre. This does not force their smoothing parameters to vanish in $A$. The bound is relative to a full smooth chart with these parameters free. Other smooth decorations, including the choice of auxiliary sections, can be included. We first describe its equations and their degeneration, then prove the estimate in Section~\ref{fourier}.

\subsection{Incoming specialization and choices of poles}
One can replace the prescribed $p(t)$ by the constant $p(0)$ for this estimate. For any irreducible family in the original locus, rescale the entire jets by $t\mapsto\lambda t$. Over $\lambda\ne0$ this gives a family of dimension one greater, with incoming jet $p(\lambda t)$. Its closure meets the fibre at zero by contraction of every individual jet to its centre. The dimension there is at least that of the original family by the principal ideal theorem. The regular equations, the incoming specialization and the closed prefix constraints still hold. The open conditions on centres can be retained by working over an open of the fixed central stratum since contraction leaves the centre unchanged. This argument uses the base as part of the family. In particular we have not fixed the higher coefficients of a smoothing parameter.

Choose coordinates $[Z:w:y]$ on the target with $p(0)=(1,0,0)$ and
\begin{equation}\label{normal}
 f=Z^2w+Z\big(Q_0(y)+wL_1(w,y)\big)+G(w,y).
\end{equation}
Here $Q_0$ is the tangent quadratic, $L_1$ linear and $G$ cubic. The choice of $Z$ can be general subject to its normalized value at $o$. It has simple zeros at points $b_i$ on the respective lines disjoint from all markings and nodes. Work locally on the resulting open. At the centre an independent linear section on a line has a unique simple zero away from the prescribed finite set for a general $Z$, so such opens cover. After étale localization the zeros label moving smooth sections. With the scalar at $o$ fixed, their positions are smooth coordinates in place of the remaining $m$ coefficients of $Z$. Indeed the kernel of evaluation at them is the span of $Z$, as division by $Z$ leaves a global regular function. Simplicity of the zeros then identifies their infinitesimal displacements with the evaluation variations up to units.

For each $i$ let $h_i$ now denote a relative rational function with its only pole a simple pole at $b_i$, normalized by a local generator of its principal parts and by $h_i(o)=0$. This notation is local to the pole construction. Such functions exist by $H^1(\OO)=0$ and are unique after these choices. The tuple divided by $Z$ has coordinates in the basis $1,h_i$, and the cubic divided by $Z^3$ uses the basis
\[
                  1,\quad h_i,\ h_i^2,\ h_i^3\quad(1\le i\le m).
\]
Indeed these bases follow by comparison of successive principal parts and the ranks of the direct images. For $i\ne j$ one has
\begin{equation}\label{product}
       h_i h_j=h_j(b_i)h_i+h_i(b_j)h_j .
\end{equation}
The difference has no poles and vanishes at $o$. Moreover $h_j(b_i)$ is divisible by $\tau_j$ in the regular local ring of the base. When the edge to $j$ persists, the function is constant zero on the other side. Write
\begin{equation}\label{coefs}
                     h_j(b_i)=\tau_j c_{ij}.
\end{equation}

\subsection{The order of every disjoint minor}

\begin{lemma}\label{minors}
Let $I,J$ be disjoint sets of line indices of equal size. For each internal edge $e$ let $\Delta_e$ be the number of descendants in $I$ minus the number in $J$, in the orientation away from $o$. Then
\begin{equation}\label{minor}
 \det(c_{ij})_{i\in I,j\in J}
       =\text{unit}\cdot
        \prod_e \sigma_e^{(\Delta_e^2-\Delta_e)/2}.
\end{equation}
The formula remains true on setting every terminal parameter $\tau_i$ to zero.
\end{lemma}
\begin{proof}
Use the degree-one coordinate from $\OO(o)$, with $o$ at infinity and two additional sections on the root fixing the affine coordinate. This linear system contracts all other components of a fibre. It is defined relatively since the line bundle has two sections and is generated on each fibre by the normalization argument of Section~\ref{chart}. Write $z_i$ for the coordinates of $b_i$. On the generic smooth fibre
\[
                    h_j=\frac{\lambda_j}{z-z_j}.
\]
The difference $z_i-z_j$ is a unit times the product of node parameters common to the two paths from the root. To see the support, the two sections remain distinct, and their images agree precisely when both are contracted to the same attaching point on the component of $o$. Near the labelled central fibre this occurs precisely along the indicated boundary divisors. Along the generic point of any such divisor only that node persists.

We spell out the multiplicity calculation at that node. In coordinates $xy=u$ let $x$ be the parameter on the component on which the function has degree one and $y$ the parameter on the contracted side. Subtract the common central value. On the first branch the function then has linear term $a x$ with $a\ne0$. On the second, away from the node, the first-order variation has principal part $a/y$ by substituting $x=u/y$ modulo $u^2$. Terms divisible by $u$ in the local lift contribute regular functions of $y$ there. The variation is regular elsewhere on that side because the pole lies on the first branch. This function with a single simple pole on a projective line has degree one, so separates the two distinct sections on the contracted side. Their movements contribute nothing to this first difference since the central function is constant there. This proves simple vanishing. The regular local base is factorial and the complement of the boundary is smooth-source, where the two coordinates differ. These divisor multiplicities give the asserted unit factorization.

Similarly $\lambda_j$ is a unit times the product of the parameters of the whole path to $j$. Evaluate $h_j$ at a spare root section distinct from $o$ and all attaching points and multiply by its unit coordinate difference from $z_j$. The value is the difference from $h_j(o)=0$ for the coordinate supplied by $\OO(b_j)$. This time the contraction is to the component of $b_j$. The two root sections have the same image precisely for the edges separating the root from $b_j$, with simple factors by the same first-order calculation. The chosen principal part is a generator, so introduces no extra zero.

Now on the generic fibre use the Cauchy determinant \cite{Krat} for $1/(z_i-z_j)$ and the column factors $\lambda_j/\tau_j$. For an internal edge with $a$ descendants in $I$ and $b'$ in $J$ the exponent is
\[
             b'+\binom a2+\binom{b'}2-ab'
                    =\frac{(a-b')^2-(a-b')}{2}.
\]
The terminal factors cancel with $\tau_j$. All remaining exponents are nonnegative. The identity therefore holds with a unit in the local ring, and setting the terminal parameters to zero preserves the unit.
\end{proof}

\subsection{The leading equations}
Put $\rho=r(p(0))\in\{0,1\}$. If $\rho=1$ write $y=(x,y')$ with $Q_0=x^2$, and if $\rho=0$ put $y'=y$, omitting $x$. Write $C(y')$ for $G$ on $w=x=0$ and $P$ for the polarization of $C$. The full dimension $d_0$ of $y'$ and a dimension $d$ on which $C$ has a smooth section are
\begin{equation}\label{sectiondims}
\begin{array}{c|cc}
 \rho&d_0&d\\ \hline
 0&n-2&n-2\\
 1&n-3&n-4 .
\end{array}
\end{equation}
This is the kernel calculation in Proposition~\ref{positive}. In rank zero the entire restriction is smooth since a singular vector would lead to a line in the Gauss fibre. In rank one the possible singular set is finite projectively, giving the stated general section.

After division by $Z$ write
\[
            y'=\sum h_i u_i,\qquad x=\sum h_i x_i,
                       \qquad w=\sum h_i w_i.
\]
There are no constant terms because the incoming vector is prescribed and normalized. The constant cubic equation is automatic. All $w_i$ and, in rank one, all $x_i$ vanish at the centre. Indeed the restrictions to the individual lines at that centre lie on the tangent hyperplane and satisfy the tangent quadratic. Assign weights
\[
             \wt(\tau_i)=2,\qquad\wt(x_i)=1,\qquad\wt(w_i)=3,
\]
with all the $u_i$ and other smooth parameters of weight zero. Here and below $\wt$ denotes the indicated auxiliary weight. Use the leading equations in powers $h_i,h_i^2,h_i^3$ respectively at weights three, two and zero.

For the first powers the leading equations solve the $w_i$ with identity linear part. To verify this, $w$ contributes $w_i$ directly. Lowering the power of a product of different $h$'s by one in \eqref{product} introduces at least one terminal parameter, of weight two. In the quadratic term $x^2$ the two coefficients already have total weight two and a first power requires one reduction. In $wL_1$ at least weight three is present before a reduction. A cubic requires two reductions to reach a first power. In particular nothing else contributes at weight three. The square contributes $x_i^2$ in the second-power equation, and the transverse product $h_i^2h_j$ contributes $\tau_j c_{ij}$ to its second-power coefficient at $i$. A product of three distinct functions has only first powers by \eqref{product}. Terms of the cubic containing $w$ or $x$ have strictly higher weight after any reduction to a second power. Thus, after eliminating the normals and scaling rows and the separate square variables by nonzero constants, the system is
\begin{align}
  C(u_i)&=0,\notag\\
  P\left(u_i,u_i,\sum_{j\ne i}\tau_j c_{ij}u_j\right)+x_i^2&=0
                          \qquad (1\le i\le m).
 \label{mixed}
\end{align}
The squares are absent when $\rho=0$, and $c_{ij}$ now denotes its value at all terminal parameters zero. In the second line the factor three from polarization has been absorbed by the stated scaling. The square variables have no occurrence in the cubic rows.

There is a point of care concerning this limit. Regular functions on the smooth base need not be polynomials in the node coordinates. At a fixed centre one can use completed smooth coordinates, or their finite truncations on jets centred there. Substitute the indicated powers of a parameter in the positive-weight variables, leave all weight-zero coordinates unchanged, and divide the rows by the indicated powers. This is regular at zero by the product calculation. Every centre under consideration is fixed by this scaling. The nonzero fibres are isomorphic to the original centred conditions, and the dimension comparison at the constant jet of Section~\ref{methods} applies. For the prefix conditions simply specialize the evaluation into its closed constraint, with no division by powers. All these systems on centred jets are invariant under dilation of $t$. In summing over centres the comparison holds pointwise over the same centre space, so the fibre dimension theorem bounds the original union by the special union. This also explains why the contraction of the incoming jet was performed before choosing these weights.

At a designated section of line $i$ the transverse evaluation in the limit is a unit times $u_i$. Indeed with terminal parameters zero only $h_i$ is nonzero there. On that line it has a zero at the incoming node and a pole at $b_i$. The section avoids both. The frame factor of $Z$ is a unit as well. Both units are fixed by the base and pole data and thus independent of the unknown directions. After projection to transverse coordinates the allowed prefixes have dimension at most $2a_i$ by Lemma~\ref{ev}. We may discard any other constraints on normal or square coordinates. In particular the square variables may be counted as unrestricted in \eqref{mixed}. The order conditions on $\tau_i,\sigma_e$ will be measured in the full base, even though the functions $c_{ij}$ in these equations no longer depend on $\tau_i$.

\section{Geometric rank of the mixed cubic}\label{ranks}

\subsection{Three-slot restrictions}
For a trilinear tensor $F$ on vector spaces $U_1,U_2,U_3$ over an algebraically closed field define its geometric rank, in the terminology of \cite{KMZ}, by
\[
             \Gr(F)=\codim_{U_1\times U_2}
                 \{(u,v):F(u,v,-)=0\}.
\]
A linear restriction in the first or second slot cannot increase this rank by conical intersection. Restricting the third slot discards equations, so cannot increase it either and loses at most the codimension of the restricting subspace. Pulling a slot back by a surjective linear map preserves the rank. The ranks of tensors in direct sum on three corresponding direct sums add, since the loci of pairs are products. The locus $\Gr(F)\le s$ in a family is closed, by upper semicontinuity of the dimensions of the projectivized homogeneous zero loci. This includes the case where only the origin is present by using dimension $-1$ for the empty projective set.

For $A$ of length $N$ put $\tr(a)=[t^{N-1}]a$ and $\ell(a)=N-\ord a$. This trace denotes the top coefficient, and $\tr(ab)$ is a perfect pairing over $k$. The following equality is the reason to keep the whole truncated-ring structure of a diagonal term.

\begin{lemma}\label{diagonal}
For a smooth cubic of dimension $d$ in vector coordinates with polarization $P$, the tensor
\[
             (u,v,w)\longmapsto\tr(aP(u,v,w))
                    \quad\text{on }(A^d)^3
\]
has geometric rank $d\,\ell(a)$.
\end{lemma}
\begin{proof}
For $a=0$ there is nothing to prove. Otherwise pass to length $l=\ell(a)$ by dropping free layers and absorb the unit in one argument. At this length the contraction vanishes exactly when $P(u,v,-)=0$ over the ring, by perfectness of the pairing. For fixed Smith orders $s_i$ of $P(u,-,-)$ the cost on $u$ is at least $\sum_i s_i$ by Lemma~\ref{full}. The cost on $v$ of belonging to its kernel is $\sum_i(l-s_i)$. The total is at least $dl$, and taking $u=0$ gives equality.
\end{proof}

\subsection{The translated system}
Fix the base jets and the actual transverse prefixes in \eqref{mixed}. Write
\[
 u_i=u_{i,<a_i}+t^{a_i}v_i,\qquad
 R_0=\sum_i\ord\tau_i+\sum_e\ord\sigma_e .
\]
We use full lifts for $v_i$, removing the unused free layers at the end. For multipliers $A_i,B_i\in A$ form the scalar combination by applying $\tr$ to the sum of $A_i$ times the first rows and $B_i$ times the second. Set
\[
          b_i=\ell(B_i),\qquad b_*=\sum_i b_i,\qquad H=\sum_i a_i .
\]
The homogeneous cubic in the translation variables is
\begin{align}
 \sum_i\tr\left(A_i t^{3a_i}C(v_i)\right)
 \ +\sum_{i\ne j}\tr\left(
 B_i t^{2a_i+a_j}\tau_j c_{ij}P(v_i,v_i,v_j)
 \right).
 \label{translated}
\end{align}
The affine prefix values affect only lower terms. Denote by $s$ the geometric rank of the symmetric polarization of \eqref{translated}, and put $x=s/d$ with $d$ as in \eqref{sectiondims}. We first estimate $b_*$ and then the dimension of the possible $A_i$ together with this bound.

For disjoint equal-sized sets $I,J$, restrict slots one and two to $I$ and slot three to $J$, in all cases to the smooth $d$-space. Only the terms with repeated index in $I$ survive. Up to a common nonzero factor the tensor is
\[
 \sum_{i\in I}\tr\big(B_i t^{2a_i}P(v_i,v_i',w_i)\big),
       \qquad w_i=\sum_{j\in J}\tau_j c_{ij}t^{a_j}v''_j.
\]
If the $w_i$ were unrestricted, the rank would be $d\sum_{i\in I}(b_i-2a_i)_+$ by Lemma~\ref{diagonal}. The codimension of the available $w_i$ is at most $d$ times the order of the lifted scalar determinant. For clarity, lift the smooth parameters to power series of the indicated orders, lifting a zero parameter to order exactly $N$. In smooth coordinates this also lifts the other chart functions by formal smoothness or étaleness. The $c_{ij}$ used here are on the base with terminal parameters zero. Lift them there and use independent lifts of the factors $\tau_j$ outside them. Lemma~\ref{minors} gives the determinant order before reducing modulo $t^N$, where cokernel lengths can only decrease. This proves
\begin{align}
 x\ \ge\ L_{I,J}:={}&\sum_{i\in I}(b_i-2a_i)
 -\sum_{j\in J}(\ord\tau_j+a_j)\notag\\
 &-\sum_e \frac{\Delta_e^2-\Delta_e}{2}\ord\sigma_e .
 \label{mixedlower}
\end{align}
This lower bound holds for every choice of the diagonal multipliers, even when its right hand side is negative.

\subsection{Alternating sets and the diagonal family}
Order the leaves so the descendants of each edge are consecutive, using any ordered traversal of the rooted tree. When $m$ is even, assign alternate leaves to $I,J$ and average over exchange of the two colours. When $m$ is odd, first omit one leaf uniformly, then alternate in the remaining order and exchange colours with equal probability. Put
\[
                     \theta=\frac{\lfloor m/2\rfloor}{m}.
\]
Each leaf belongs to either specified colour with probability $\theta$. Every surviving descendant set is consecutive and has discrepancy $0$ or $\pm1$. Its average contribution to the edge coefficient in \eqref{mixedlower}, conditional on odd surviving size, is $1/2$. For odd $m$, if the original descendant count is $h$, the probability of odd surviving size is $h/m$ for $h$ even and $(m-h)/m$ for $h$ odd, in either case at most $(m-1)/m$. For even $m$ the coefficient is at most $1/2$ on average. Thus its expectation is at most $\theta$ in all cases. Averaging gives
\begin{equation}\label{avg}
                       b_*\le x/\theta+R_0+3H .
\end{equation}

Fix all $B_i$ for the moment. Let $S$ be the closed set of tuples of $A_i$ giving rank at most $s$. Whenever $S$ is nonempty, \eqref{mixedlower} and \eqref{avg} hold with $x=s/d$ even if no rank equals $s$. We have
\begin{equation}\label{dimS}
                             \dim S\le x+3H .
\end{equation}
In fact at infinity in its projective closure the tensor family becomes diagonal after homogenizing in the $A_i$, and the rank upper bound remains closed. Restriction to the smooth sections and Lemma~\ref{diagonal} show that every direction $(U_i)$ there satisfies
\[
                  \sum_i(\ell(U_i)-3a_i)_+\le x .
\]
A stratum of prescribed lengths of the $U_i$ has affine dimension their sum. Thus all such directions in affine space have dimension at most $x+3H$. Passing to projective directions subtracts one, and a positive-dimensional closed affine component meets infinity in dimension one less than its own. This proves \eqref{dimS} also for zero-dimensional $S$.

\section{A separate projection for each omitted line}\label{odd}

\begin{prop}\label{joint}
With the notation of Section~\ref{ranks}, if $S\ne\varnothing$ then
\begin{equation}\label{jointbound}
                        b_*+\dim S\le 3x+R_0+6H.
\end{equation}
\end{prop}
\begin{proof}
If $b_*\le2x+R_0+3H$, apply \eqref{dimS}. This always handles even $m$ by \eqref{avg}. Suppose $m=2k+1$ with $k\ge1$. We can now assume
\begin{equation}\label{large}
                        b_*\ge2x+R_0+3H .
\end{equation}

Omit a particular index $\ell$ and let $I,J$ alternate on the remaining indices. Denote by $\pi_\ell$ projection onto the single coordinate $A_\ell$. We prove
\begin{equation}\label{oneproj}
                   \dim\pi_\ell S\le x-L_{I,J}+3a_\ell.
\end{equation}
In the three slots retain the smooth sections at the sets of indices
\[
                  I\cup\{\ell\},\quad I\cup\{\ell\},
                         \quad J\cup\{\ell\}.
\]
Among diagonal multipliers only $A_\ell$ survives. Thus this tensor depends just on that coordinate with the $B_i$ fixed. Its rank is at most $s$ on the closure of $\pi_\ell S$ by closedness. The mixed terms with index $\ell$ in one or two positions prevent an immediate application of the direct sum formula. We remove them by a scaling in all three slots at infinity.

Take a point at infinity on a positive-dimensional component of the projective closure of this projected set. A branch approaching this point from its affine part can be obtained by cutting down to a curve and normalizing. More explicitly, take general hyperplanes through the point until the dimension is one, choosing them to cut down the intersection with the hyperplane at infinity as well. A branch of a component through the point with generic point affine has, after completion, coordinate
\[
                  A_\ell(z)=z^{-r}U(z),\qquad
            r>0,\quad U(z)\in A[[z]],\quad U(0)\ne0 .
\]
The vector $U(0)$ represents the direction. Here $z$ is distinct from the jet parameter $t$. After a ramified base change we may take $3\mid r$. Multiply the $\ell$-coordinates in \emph{each} of the three slots by $z^{r/3}$. The rank is unchanged at the generic point. All mixed terms involving $\ell$ tend to zero because their $B_i$ and the base jets are fixed and at least one coordinate is scaled. The diagonal term on that line converges to the tensor with multiplier $t^{3a_\ell}U(0)$.

The limit is the direct sum of this single diagonal tensor and the restriction $I,I,J$ used in \eqref{mixedlower}. Upper bounds for geometric rank specialize. Additivity and Lemma~\ref{diagonal} give
\[
            dL_{I,J}+d(\ell(U(0))-3a_\ell)_+\le s .
\]
In this display $\ell(U(0))$ denotes the length function, with the index $\ell$ fixed. The mixed bound itself gives $x\ge L_{I,J}$. Hence the affine vectors representing directions belong to the linear subspace of multipliers of length at most $x-L_{I,J}+3a_\ell$. This subspace has dimension at most that quantity by the order filtration of $A$. The hyperplane section at infinity proves \eqref{oneproj}. If the projection has dimension zero, the bound already follows from $x\ge L_{I,J}$.

Average \eqref{oneproj} over reversing the colours for each omission and then sum over $\ell$. Each leaf has total weight $k$ in either colour. For every internal edge the number of omissions giving odd surviving size is at most $m-1$, as in the averaging for \eqref{avg}. Its total coefficient after colour averaging is at most $k$. The dimension of $S$ is at most the sum of its separate projection dimensions since $S$ is contained in the product of their closures. We get
\[
 \dim S\le\sum_\ell\dim\pi_\ell S
       \le m x-kb_*+kR_0+(3k+3)H .
\]
Using \eqref{large} with the nonpositive coefficient $-(k-1)$ yields
\begin{align*}
 b_*+\dim S
    &\le m x-(k-1)b_*+kR_0+(3k+3)H\\
    &\le 3x+R_0+6H .
\end{align*}
The coefficient vanishes for $k=1$, so the argument includes three lines.
\end{proof}

\begin{example}[Three lines]
For a single contracted component with three terminal edges and no internal edges, take $a_i=0$. The estimate \eqref{avg} alone gives $b_*\le3x+R_0$, so using \eqref{dimS} separately would give $4x+R_0$. If line three is omitted, the two alternating choices give
\[
 \dim\pi_3 S\le x-\frac{b_1+b_2}2+
                          \frac{\ord\tau_1+\ord\tau_2}2.
\]
Adding the other two projected bounds gives $\dim S\le3x-b_*+R_0$. The coefficient of $x$ saved here is needed when $d=12$ and the subsequent character estimate saves $s/4=3x$. For more complicated trees the edge exponents in \eqref{minor} allow the same aggregation.
\end{example}

\section{Character sums and the dimension of the group}\label{fourier}

The rank estimate is an algebraic statement in characteristic zero. We explain how to deduce a dimension inequality using finite fields. The length and number of equations are held fixed throughout this argument. In particular constants in point-counting estimates need no uniformity as the tree, degree or length varies.

\subsection{A dimension principle}
Let $P_1,\ldots,P_L$ be polynomials of degree at most three in $a$ scalar variables over $k$. Suppose their multiplier space has a finite constructible partition. On each stratum of dimension at most $D'$ suppose that the polarization of the cubic part of the corresponding linear combination has geometric rank at least $s$. Allow a disjoint block of variables with only a quadratic and possibly linear dependence in the combination, without cross terms with the first block, with quadratic rank at least $b'$ on the stratum. We include these variables in $a$. An empty block is allowed. If on every stratum
\begin{equation}\label{dimensionprinciple}
                          D'-s/4-b'/2\le E ,
\end{equation}
then the common zero set has dimension at most $a-L+E$.

To prove this, put the coefficients, strata and families of rank tests over a finitely generated integral $\Z[1/6]$-algebra. Shrink its spectrum so that the strata cover, the indicated dimension bounds remain valid and the rank tests hold everywhere on the strata. Indeed dimensions of constructible fibres for finite type morphisms are constructible, as are the existence of a point violating a rank test and the dimension of the common zero set \cite{EGA}. The geometric rank test itself concerns the fibre dimension of the homogeneous bilinear equations of contraction. We may ensure that the dimension of the solution fibre equals the geometric generic dimension, unless the latter is empty when there is nothing to prove. Take a closed point in this nonempty open, with finite residue field. We will use finite extensions of this one residue field.

Over an extension $\F_q$ take a nontrivial additive character $\psi$. For the part $P$ of a scalar combination on the first block use normalized averages. Two differences give
\begin{align*}
 \left|\mathbb E_v\psi(P(v))\right|^4
   &\le\mathbb E_h
       \left|\mathbb E_v\psi(P(v+h)-P(v))\right|^2\\
   &\le \mathbb E_{h,h'}\left|
        \mathbb E_v\psi(\Delta_{h'}\Delta_h P(v))\right|.
\end{align*}
Here $\Delta_h P(v)=P(v+h)-P(v)$. The first line follows by writing the squared norm as a difference average and using Cauchy--Schwarz. The second difference is affine linear in $v$ with linear part $6F(h,h',v)$ for the polarized cubic $F$. The inner average vanishes unless the contraction is zero. The locus of such pairs in the double variable space has codimension at least $s$, hence a fraction $O(q^{-s})$ of the rational points of that space, uniformly since its defining degrees and number of variables are bounded. One may bound the total degrees of its components by Bézout and apply the affine degree bound for rational points \cite{LR}. This gives a normalized bound $O(q^{-s/4})$. A single difference on the quadratic block bounds the squared norm by the fraction in the radical, at most $q^{-b'}$. The bounds multiply by independence.

Orthogonality expresses the number of common zeros as $q^{a-L}$ times the sum of the normalized averages over all scalar multipliers. Each stratum has $O(q^{D'})$ points by a finite decomposition into locally closed sets with bounded degrees. Thus the count is $O(q^{a-L+E})$. Along extensions over which a top-dimensional geometric component is defined, the Lang--Weil estimate \cite{LW} gives a lower bound of order $q^{\dim}$ for that component. This proves the dimension principle, including nonreduced schemes after passing to their support. The specialization used only constructible properties of a fixed system. It does not require the characteristic-zero differentiations of Smith orbits to apply in every residue characteristic.

\subsection{Applying the principle}
Return to \eqref{mixed} after fixing base jets and prefixes. There are $2mN$ scalar equations. Perfectness of $\tr$ identifies the scalar multiplier space exactly with the tuples of $A_i,B_i$. Partition by $b_i$ and $s$, using the rank of \eqref{translated}. The $B_i$ of fixed lengths range in dimension $b_*$. For each choice the remaining dimension is bounded by $\dim S$ from Section~\ref{ranks}, using the upper bound $s$ on rank. By fibre dimension this bounds the dimension of the stratum in the diagonal coordinates even when not all $B_i$ occur.

For tangent rank zero, $d=n-2\ge12$. Proposition~\ref{joint} gives
\begin{equation}\label{casezero}
        b_*+\dim S-s/4
         \le R_0+6H+(3-d/4)x\le R_0+6H.
\end{equation}
There is no quadratic block. In rank one, $d=n-4\ge10$. The separate form $\sum_i\tr(B_i x_i^2)$ has scalar rank $b_*$ since multiplication by $B_i$ has image of dimension $b_i$ and the pairing is perfect. The simpler estimates \eqref{avg} and \eqref{dimS} give
\begin{align}
 b_*/2+\dim S-s/4
 &\le R_0/2+\tfrac92 H+
             \left(1+\frac{1}{2\theta}-\frac d4\right)x\notag\\
 &\le R_0+6H .
 \label{caseone}
\end{align}
Here $\theta\ge1/3$ for every $m\ge2$. In both cases the dimension principle applies with $E=R_0+6H$. Dropping the unused layers of the translation variables subtracts the same dimension from the ambient and solution spaces. The resulting cost for \eqref{mixed} on the free coordinates is at least
\begin{equation}\label{rowcost}
                         2mN-R_0-6H .
\end{equation}
This holds for every choice of data over any algebraically closed field of characteristic zero. It applies in particular over geometric generic points of the base and prefix strata. One can spread the data separately for each such point. No interchange of a limit in the field size with a limit in the length is involved.

\begin{proof}[Proof of Proposition~\ref{group}]
For the leading equations the $m$ normals cost $mN$. The position of the transverse prefixes in their allowed sets costs at least $(d_0-2)H$ by Lemma~\ref{ev}, since the full prefix space has dimension $d_0H$. The smoothing orders cost $R_0$ in independent smooth coordinates, with zero of order $N$ costing $N$. These costs and \eqref{rowcost} give
\[
             mN+(d_0-2)H+R_0+2mN-R_0-6H
                 =3mN+(d_0-8)H .
\]
As $d_0\ge n-3$, this is at least \eqref{groupbound}. The finite union over all orders preserves the bound. The scalar coefficients of $Z$ are included through the moving pole sections. They have full smooth dimension and cause no further cost or gain. By the centred degeneration of Section~\ref{poles} the same lower bound holds for the original equations with constant incoming vector, and contraction of the incoming jet proves the general case.
\end{proof}

\begin{remark}
The use of the actual powers $t^{a_i}$ in \eqref{translated} is important for these estimates. An arbitrary codimension bound for restricting all three slots would lose an amount proportional to $d_0H$ in geometric rank. Here the loss is measured in lengths of individual multipliers, and the final error in \eqref{rowcost} is independent of $d_0$. Likewise the slope in \eqref{casezero} is exactly zero at $n=14$. A strict saving in the character sum is unnecessary. Strict inequalities at singular centres will come from the geometry of the node divisors.
\end{remark}

\section{Assembly on a partial smoothing}\label{assembly}

\subsection{Cutting the tree}
Choose one positive component as root and an extra smooth point on it for the first evaluation. This may be done in a smooth cover. Orient the tree away from this component. For each outgoing node on any positive component, consider all paths starting there and stop on each path at the first positive component reached. Call these the children at that attachment. There can be no children on a contracted tail. Across a direct edge to a positive component there is just one child. The incoming node of every positive component other than the root occurs exactly once in this description.

At an attachment classify the centre by the tangent rank at its evaluation. When the intervening part is contracted, all its central values agree projectively. Separate the degree-one children, called lines, from children of degree at least two. Make the following choice of node parameters to keep free.
\begin{enumerate}
\item If the rank is at most one and at least two children are lines, use all these lines in a single piece of Section~\ref{poles}. Leave the edge from the parent to the contracted part unsmoothed. Its preimage on the contracted side gives the section $o$. Allow the terminal edges to the selected lines and all internal edges of the contracted subtree spanned by their paths from $o$ to smooth.
\item Keep every other edge unsmoothed. This includes edges into higher-degree children, edges on contracted branches outside the selected paths, and all edges at attachments which do not give a group in the first rule.
\end{enumerate}
The choices are disjoint, since paths to first positive descendants stop when they reach one. A line in a moving piece may have its own outgoing attachments. These are marked sections on that piece until the next piece is attached. Higher-degree children whose paths branch off a moving contracted subtree receive values at their own cut sections. These values need not agree to higher order with the original attachment value, and the estimate for a higher-degree child allows arbitrary prescribed primitive incoming jets.

Let $j$ be the number of edges kept unsmoothed and $S$ the smooth coordinate slice in $M$ defined by their parameters. This slice depends on the central tree and rank conditions only. In particular it is independent of $N$ and all higher jet data. A contracted component left by itself transmits its value in compatible frames. It contributes no additional section coordinates once its incoming vector has been prescribed.

\subsection{Parameters and gluing}
We explain why costs from the pieces may be added. Locally with labelled branches a deformation preserving the cut nodes is obtained by deforming the pieces with preimages of the cuts as extra disjoint smooth sections and then gluing the sections in pairs. The inverse is partial normalization at the labelled persistent nodes. In the local model $xy=0$ over the base, functions are pairs of branch functions with the same constant term, which gives these two inverse descriptions also over nonreduced bases. Line bundles are glued by invertible identifications of their fibres at the cuts. In a smooth chart frames and gluing scalars may be adjoined, or the scalars can be absorbed by propagation of frames along the tree. These are smooth choices. Coordinate and frame choices on pointed rational components are likewise smooth parameters. This description permits the smooth data of each piece to be introduced when that piece is counted.

In particular the deformations of a moving piece are counted over their own smooth base. Fixing the preceding piece and the gluing identification fixes an incoming vector in a chosen frame at $o$, while the positions of sections, parameters of its internal and terminal nodes, and other smooth coordinates on its base can still vary. Evaluation at $o$ on its space of sections is onto by the normalization argument for nonnegative multidegree. One can choose this frame in the chart of the new piece and impose the incoming value in that frame. After the estimate, outgoing evaluations are read off in frames at the other marked sections. A unit transition in the transmission changes neither the orders nor membership in the prefix sets.

The normalization sequence at the cuts gives a useful check on ambient dimensions. There is one initial vector, followed by $D$ additional vectors for each individual positive component of degree $D$ and $m$ for a group of $m$ lines. For the cubic power there is one initial scalar row, followed by $3D$ and $3m$ respectively. The fixed incoming value on a piece satisfies the equation, so its constant cubic row is already accounted for. These numbers total $n(e+1)$ scalar section coordinates and $3e+1$ scalar equations before taking jets. The base dimensions are those of the slice, with all smooth frame choices made on both sides of each comparison. In particular no smoothing parameter counted in Proposition~\ref{group} has been fixed earlier in the succession of estimates.

\subsection{Which initial segments to retain}
At length $N$ stratify further by the actual second Smith orders $h_j$ at the outgoing attachments of each positive component. Only points of tangent rank at most one at the centre have positive order. For a component of degree $D$, select up to $D$ of its outgoing points with the largest positive orders and let $H_D$ be their sum. This notation is local to each component. The selection may depend on the stratum at this length. Ties can be resolved in a fixed order on the labelled points. Retain for each selected point the condition of membership in $D_{h_j}^{\rm ev}$ at length $h_j$. These constraints hold on the actual stratum by Lemma~\ref{ev}. For a line inside a group this requires only one further section, as allowed in Proposition~\ref{group}. The designated sections are distinct at the centre from each other and from the incoming one.

Begin with the free evaluation at the extra smooth point on the root. Its cubic costs $N+(n-3)h_{\rm root}$ or more by Lemma~\ref{ev}. This covers any incoming loss on the root if that component is a line. Count outward using the following inequalities.
\begin{itemize}
\item A degree $D\ge2$ component gives cost at least $3DN+(n-12)H_D$, whatever its incoming evaluation.
\item An individual line gives at least $3N+(n-8)H_1-\eta$ with $\eta$ at its incoming vector.
\item A group of $m$ lines gives at least $3mN+(n-11)\sum H_1$, the sum over those lines, with no incoming loss.
\end{itemize}
The first two follow from Proposition~\ref{positive} and the third from Proposition~\ref{group}. Each bound was obtained by enlarging the stratum to closed prefix conditions as appropriate. To apply the bounds successively one projects the actual stratum. Its image in the earlier variables satisfies all the retained conditions on them. The fibre over any point in that image has the prescribed incoming data for the next estimate. Enlarging an earlier image for its dimension estimate therefore does not require the later fibre bound to hold with the same orders at every point of the enlargement.

The only remaining losses are at incoming ends of individual lines away from the root. At a given outgoing attachment there is at most one such line with positive loss. If two or more lines had been present there at low rank they would have formed a moving group. Where an individual line is affected, all intervening contracted components transmit the parent's value up to a unit because the corresponding nodes are unsmoothed. At rank zero the loss is at most $h_j$ and at rank one at most $h_j/2$. Thus the total charged to a parent is at most
\[
                          \sum_j w_jh_j\le2H_D
\]
by Corollary~\ref{weight} on its central map. The argument applies also to a parent which is a line inside a moving piece, since its central map is still a degree-one morphism on the original rational component.

\begin{prop}\label{slice}
On the chosen slice, the jets satisfying the coefficient equations with centres in the indicated tree and rank stratum have cost at least
\begin{equation}\label{sliceestimate}
                         (3e+1)N+(n-14)\sum H_D
\end{equation}
on each order stratum, the sum being over all positive components. In particular they cost at least $(3e+1)N$ over the given centre stratum for every length.
\end{prop}
\begin{proof}
Sum the preceding inequalities. Each selected unit gives at least $n-12$ before subtracting at most two on average on its component. The initial cubic and the $3e$ further rows give the indicated main term. The order stratification is finite at each length, proving the final statement.
\end{proof}

\subsection{The case of a single cut}
The coefficient $n-14$ vanishes at the endpoint of the theorem. If $j\ge2$, two cut divisors will give the required extra cost. If there is a moving group and $j=1$, the only unsmoothed edge must be the incoming edge of that group. Its positive parent must be the root, since a nonroot positive parent would either have its own unsmoothed incoming edge or belong to an earlier group with another such edge. No other positive component can occur beyond the root and the lines in this group. Indeed a further individual child or another group would need an additional unsmoothed edge. There are therefore no individual child losses. The root has an attachment of positive order, so $H_D\ge1$ there at every length. Before subtracting any outgoing losses we obtain cost at least
\[
                             (3e+1)N+n-12
\]
on the slice. This already supplies two extra conditions. A moving group cannot occur with $j=0$. If no group occurs, every edge is kept unsmoothed, so the remaining cases have at most one node in the original source.

\section{Adjunction and the proof of terminality}\label{conclude}

\begin{proof}[Proof of Theorem~\ref{main}]
Work in the smooth ambient chart of Section~\ref{chart}. Let $W$ be the locus of centres in the solution scheme with fixed labelled tree and fixed tangent rank strata at the attachments. We can work locally with $W$ closed by shrinking the ambient open. For the chosen slice $S$, the restricted ideal is the actual cubic ideal there. It is nonzero near the centres. Indeed the line bundle is generated at a smooth point for a nonnegative multidegree, and a vector giving a nonzero cubic value can be assigned there before restricting to the open of stable tuples. Thus the coefficient ideal cannot vanish identically on a neighbourhood in that bundle.

Apply \eqref{contactformula} to Proposition~\ref{slice} on the same slice at every length. We get $\mld_W(S,(J|_S)^c)\ge0$ for $c=3e+1$. Adjunction and removal of the $j$ coordinate divisors as in Section~\ref{contact} now give cost at least $cN+j$ in $M$. In particular at every centre with at least two cut edges we have cost at least $cN+2$. In the case of one cut and a moving group the stronger bound of Section~\ref{assembly} gives the same conclusion. For any nodal centre there is at least one cut, since the root is positive and no edge out of the root is allowed to smooth in our choice.

If there is a single node and no group, Proposition~\ref{node} gives the bound $cN$ on its slice. For the locus where the differential in $M$ has deficient row rank, the restricted differential is also deficient. Proposition~\ref{node} gives $cN+1$ on the slice over those centres. The coordinate and frame trivializations described there ensure that the fixed-source estimate holds with all smooth parameters of the slice. Removing the node divisor after adjunction gives $cN+2$. For a smooth domain use Proposition~\ref{binaryprop} directly in smooth coordinates on the pointed rational source and the line bundle. This gives $cN$ everywhere and $cN+2$ on jets with deficient centre.

Combining these bounds, write $Z=V(J)\subset M$ and $B$ for the locus in $Z$ where the differential has rank less than $c$. On each equidimensional ambient chart of dimension $a$ we have
\begin{align*}
 \dim J_{N-1} Z &\le N(a-c),\\
 \dim \{\gamma\in J_{N-1}Z:\gamma(0)\in B\}
      &\le N(a-c)-2 .
\end{align*}
The same inequalities hold on open restrictions. For each fixed length the union used in their proof is finite locally, by the bounded number of trees, centre ranks and orders. At length one the equation count proves that $Z$ is a local complete intersection of pure dimension $a-c$, and $B$ is its singular locus by the Jacobian criterion. It is normal by Serre's criterion. At any length every jet component has dimension at least $N(a-c)$ by the number of scalar equations on the smooth ambient jets. Hence the jet schemes are again local complete intersections, and the displayed codimension-two bound gives regularity in codimension one, since jets over smooth centres are smooth. They are normal. By Ein and Musta\c{t}\u{a} \cite[Theorem 1.3]{EM}, normality of all ordinary jet schemes of a normal local complete intersection proves terminality. This argument applies on each integral component of a normal chart.

The nodal strata have strict excess already at length one, so the smooth-domain locus is dense. The open of tuples without common zeros in $Z_e$ is irreducible by Proposition~\ref{binaryprop} and nonempty. Indeed through a point of the cubic there is a line by intersecting the tangent quadratic and cubic on projective directions, and one may compose its inclusion with a degree-$e$ map of a projective line. The marked smooth-domain locus is obtained from this open and the irreducible configuration space of distinct ordered markings by changes of frame and source coordinates. It is irreducible. The dense open and reduced charts prove integrality of the stack. Its dimension on this open is
\[
            n(e+1)-(3e+1)-1+b-3=(n-3)e+n-5+b,
\]
subtracting the scalar frame and the three-dimensional projective source group.

Finally the stable-map stack has finite inertia and is Deligne--Mumford in characteristic zero. Étale locally on the coarse space it is a quotient by a finite group, by the local structure theorem for tame stacks \cite{AOV,AHR}. Such a chart has rational singularities by the complete intersection jet criterion \cite{Mus}, or by terminality in characteristic zero. Rational singularities descend under the finite quotient by Boutot's theorem \cite{Boutot} and are étale local. The coarse space is reduced by the same quotient description and irreducible as the image of the stack. This completes the proof.
\end{proof}

\subsection{Scope of the estimates}
There are several independent numerical constraints. In the initial two-vector restriction the guaranteed smooth cubic section has $n-4$ variables, and Proposition~\ref{fixed} used at least ten. In the mixed system the limiting dimensions are twelve in rank zero and ten in rank one. In rank zero the coefficient $3-d/4$ in \eqref{casezero} is nonpositive exactly for $d\ge12$. In rank one, three leaves allow $\theta=1/3$ in \eqref{caseone}. Finally the gain of $n-12$ per unit for positive components of higher degree has to cover the weighted outgoing bound $2H_D$. These inequalities explain the sufficient bound of fourteen. They do not give an obstruction to terminality in thirteen variables.

At a rank-zero point, imposing a fixed common evaluation on several lines and keeping the source fixed removes one quadratic constraint per line. The mixed equations \eqref{mixed} recover control by using the allowed node directions. Consequently our assertion concerns the total stack and does not yield the same singularity assertion for arbitrary fixed nodal fibres. The finite quotient argument at the end gives rational singularities on the coarse space without a claim on its discrepancies.

\end{document}